\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\usepackage{tikz}
\definecolor{sea}{RGB}{0,112,107}
\definecolor{rust}{RGB}{177,70,23}
\title{Inverse hyperfine spectroscopy of promethium}
\author{Banica 2.2 and ChatGPT 6.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We recover hyperfine energies from 2 unlabeled lists of optical frequencies. Under a separation assumption the ambiguity consists of all spacing words with the same letter and consecutive pair counts. The dipole and quadrupole law on the ground levels gives uniqueness. We give sharp deletion bounds and compute the exact stability radii for the nominal spectra of $^{147}{\rm Pm}$. Among 5 promethium isotopes only $^{144}{\rm Pm}$ admits closer agreement between the fitted spectra by relabeling. We determine the region of quadrupole ratios allowing this improvement. Transferring the $452$ nm ratio from $^{147}{\rm Pm}$ excludes it, whereas transferring the $468$ nm ratio leaves it possible. We give upper and lower bounds on the errors of the ground spacings in a sampled Voigt model.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
A laser excites an atom from one of several ground levels to one of several upper levels. We record a frequency, which tells us the difference of the $2$ energies. Suppose that we have lost the assignments of the lines. What can we still say about the ground levels?

Promethium offers an interesting instance of this question. Studer and collaborators \cite{Studer} studied $2$ optical transitions of neutral promethium at Mainz. They measured spectra at $452$ and $468$ nm for each of the radioactive isotopes of mass $143$ to $147$. Both start from the same electronic level. For $^{147}{\rm Pm}$ there are $6$ ground hyperfine levels and respectively $6$ and $8$ upper levels. The allowed transitions give $16$ and $18$ frequencies.

We consider the following idealization. In frequency units, write the ground energies as $e_1<\ldots<e_n$, and the $2$ families of upper energies as $u_j,v_j$. We are given the multisets
\[
 X=\{u_j-e_i:|i-j|\leq1\},\qquad
 Y=\{v_j-e_i:|i-j|\leq1\},
\]
where $1\leq i\leq n$ throughout, $1\leq j\leq n$ in $X$ and $0\leq j\leq n+1$ in $Y$. The frequencies retain their direction and their list of origin. Each list may have its own unknown frequency offset. We seek the word of positive spacings
\[
 d=(e_2-e_1,e_3-e_2,\ldots,e_n-e_{n-1}).
\]
Its letters are real numbers. For instance, the words $(a,b,a,c,a)$ and $(a,c,a,b,a)$ have the same letters and the same consecutive pairs, with multiplicity. This ambiguity actually occurs for our inverse problem.

\begin{introthm}
Let $n\geq3$. Fix any strictly increasing ground energies. Outside a finite union of proper affine hyperplanes in the upper energies, the possible ground words giving the same $2$ lists are exactly the words with the same letter counts and the same ordered consecutive-pair counts as $d$. The competing upper energies are arbitrary. In particular distinct spacings give unique recovery up to translation.
\end{introthm}

To first order the magnetic dipole constant $A$ and the electric quadrupole constant $B$ determine the hyperfine splittings. Under this $2$-constant law the spacings are values of a cubic. Every positive word of this form is uniquely recoverable under the same genericity hypothesis, even with repetitions. The competing words need not obey the law.

In practice a weak component may be missing altogether. Here a little information about the upper levels makes a considerable difference.

\begin{introthm}
Let $n\geq3$ and suppose that the ground energies and the upper energies of a complete list are strictly increasing. For generic energies, the ground word is uniquely determined after any $2n-3$ or fewer deletions from the other list, among models satisfying the same order conditions. This bound is best possible for either choice of the complete list. The identities of the missing lines are unknown.
\end{introthm}

For $n=6$ this allows the loss of $9$ components on one side. With losses on both sides, a different phenomenon occurs. Even with ordered upper energies a single deletion from each list can move the first spacing to the end. We give a positive result for increasing spacings.

For the metric question we match lines within each list, allowing a displacement of at most $\varepsilon$ for each matched line. For $2$ ground ladders put
\[
 q(e,\widetilde e)=\min_{c\in\mathbb R}
 \max_i|\widetilde e_i-e_i-c|.
\]
For $^{147}{\rm Pm}$ we take the central values of Studer and collaborators \cite{Studer}. In MHz the pairs $(A,B)$ are $(619.9,-407)$ for the common ground level, $(500,-119)$ for the upper level at $452$ nm and $(438.2,-48)$ for the one at $468$ nm. We treat the resulting frequencies as exact nominal data.

\begin{introthm}
Suppose an increasing ground ladder $\widetilde e$ and arbitrary upper energies give $2$ complete lists matching the nominal $^{147}{\rm Pm}$ spectra within $\varepsilon$ MHz. If $0\leq\varepsilon<38079/980$, then
\[
 \|\widetilde d-d\|_\infty\leq 2\varepsilon,\qquad
 q(e,\widetilde e)\leq3\varepsilon
\]
in MHz. Both constants are sharp, and both conclusions can fail at the stated endpoint.
\end{introthm}

The endpoint is about $38.856$ MHz. Yet in the same spectra $2$ unrelated frequency differences agree to better than $0.4$ MHz. This is why we assign all the lines together. Our method applies to any pair of complete lists on these graphs. It compares ranges of observed differences and bounds level errors along directed paths. The proof uses a finite enumeration in integers.

What do we gain by using the order of the upper levels or the form of their Hamiltonian, while leaving the ground spacings free?

\begin{introthm}
For the nominal $^{147}{\rm Pm}$ spectra and an arbitrary increasing competing ground ladder, the sharp common radius for $\|\widetilde d-d\|_\infty\leq2\varepsilon$ and $q(e,\widetilde e)\leq3\varepsilon$ is
\[
 \frac{190305}{3920}\ {\rm MHz}\quad\text{or}\quad
 \frac{18879309}{321440}\ {\rm MHz}
\]
for increasing upper ladders in the first case and for upper ladders obeying the $2$-constant law in the second, with no order assumption in this latter case.
\end{introthm}

These radii are about $48.55$ and $58.73$ MHz. A linear identity between $7$ lines gives the second endpoint, even when both pairs of upper constants are unknown.

What if we only ask for the ground energies modulo translation? With increasing upper ladders the radius for $q\leq3\varepsilon$ alone increases to $54719/980$ MHz. With $2$-constant upper ladders of unrestricted order this radius reaches $8375951879/36117900$ MHz, about $231.91$ MHz. Thus the overall error bound can survive the loss of the sharper estimates on individual spacings.

The Mainz team fitted the ground dipole constant separately for the $2$ transitions. For each isotope, how far must we move the lines to obtain a common ground ladder? We minimize the largest displacement, allowing each list its own offset. For $4$ isotopes the answer is the same whether we keep or erase the line assignments. For $^{144}{\rm Pm}$ the minimum falls from $24.5$ to about $22.94$ MHz even with the $2$-constant law on all $3$ ladders. Can the ratios of upper to lower quadrupole constants transferred from $^{147}{\rm Pm}$ resolve this ambiguity?

\begin{introthm}
Take the $^{144}{\rm Pm}$ Mainz fits at $452$ and $468$ nm. In MHz the respective pairs $(A,B)$ are $(329.0,131)$ and $(322.0,131)$ for the ground level, $(265.2,39)$ and $(227.6,15)$ for the upper levels. Keep the $2$-constant law on all $3$ ladders and require a common increasing ground ladder. The pairs of upper to lower quadrupole ratios allowing a match with line errors strictly below $24.5$ MHz form the union of the interiors of $2$ polygons with $21$ and $18$ vertices. Prescribing the $452$ nm reference ratio $119/407$ alone restores the labeled minimum of $24.5$ MHz. Prescribing only the $468$ nm ratio $48/407$ gives a minimum of $23.671509$ MHz to $6$ decimals.
\end{introthm}

Finally, what can be recovered directly from a laser scan? The experimental paper gives plots and fitted constants. We measure several separations on the plots, including one that distinguishes $2$ readings of the $468$ nm constants. For the intensity problem we give a separate test with synthetic Voigt profiles. Allowing the weakest component to disappear, and varying the widths and line strengths in specified intervals, we bound the largest possible error of each spacing from both sides. For example, with an initial window of $200$ MHz about each nominal center and an absolute intensity tolerance of $0.020$ at each sample, the worst error of the first spacing lies between $36.53$ and $56.09$ MHz. The original scan records have not been used.

Combination differences and closed cycles are classical tools of atomic spectroscopy. Azarov, Kramida and Vokhmentsev \cite{IDEN} describe their use in assigning spectra. Ding and collaborators \cite{Ding} use graph reinforcement learning for atomic fine structure. Vasilchenko and collaborators \cite{Water} infer $158$ levels from $686$ unassigned water lines using repeated frequency differences and closed cycles of length $4$. The dipole selection rules give us an incidence pattern. With the same relations we can then classify all possible ground ladders and prove sharp bounds on deletions and errors.

In the language of Tsakiris and Peng \cite{TP} our data come from linear measurements followed by unknown permutations. Connelly, Gortler and Theran \cite{CGT} study reconstruction on the line from unlabeled lengths. Here the $2$ bipartite graphs are prescribed, some vertices have degree $1$, and only the common part is sought. Our first result identifies the exact ambiguity with an equivalence of words studied by Karhum\"aki, Puzynina, Rao and Whiteland \cite{KPRW}. We use the direction of each optical transition in making this identification.

The present problem also has a connection with \cite{Ho}, where the zero-field energies were given and the first excitation in a magnetic field was sought. Here the zero-field energies themselves are unknown. The nuclear lifetime affects the available sample, while the optical frequencies depend on the hyperfine splittings.

The paper is organized as follows. Sections 1-3 reconstruct the ground spacings and relate them to the spin Hamiltonian. Sections 4-5 treat missing lines and stability. Sections 6-8 compute sharp radii for $^{147}{\rm Pm}$. Section 9 describes the Mainz experiment and compares the fits for all $5$ isotopes. Section 10 studies the exceptional case of $^{144}{\rm Pm}$. In Section 11 we measure line separations on the published spectra. Section 12 treats synthetic Voigt profiles.

\medskip

\noindent\textit{Acknowledgments.} We thank Claude for a detailed report, independent computations, the ordered endpoint for the ground ladder error and the observation that the $468$ nm quadrupole ratio alone allows an improvement for $^{144}{\rm Pm}$.

\section{Optical spectra}

The origin of our problem is the addition of $2$ angular momenta. Let $V_J$ be the spin $J$ representation of $SU(2)$. In an isolated electronic level of angular momentum $J$, a nucleus of spin $I$ gives the decomposition
\[
 V_J\otimes V_I=\bigoplus_{F=|J-I|}^{J+I}V_F.
\]
It is multiplicity free. A rotation invariant Hamiltonian, divided by Planck's constant, is therefore of the form
\[
 D=\sum_F e_F P_F,
\]
where $P_F$ is the orthogonal projection onto $V_F$. The analogous operator for an excited electronic level will be denoted by $U$.

There is a literal spectral interpretation of the optical data. On the space of maps between the $2$ representation spaces, with its Hilbert-Schmidt scalar product, consider
\[
 L(T)=UT-TD.
\]
This operator is self-adjoint. If $Q_G$ is the projection onto an upper summand of energy $u_G$, then $Q_GTP_F$ is an eigenvector with eigenvalue $u_G-e_F$ whenever the block is nonzero. Taking $T$ to be an electric dipole component restricts the observable pairs. A vector operator connects $F$ to $G=F-1,F,F+1$, with $0\to0$ excluded. Angular factors can impose further zeros, as discussed in Section 6. We count one line per allowed pair of multiplets, independently of the dimensions of the corresponding spaces of maps.

For $^{147}{\rm Pm}$ the nuclear spin is $7/2$. The ground electronic angular momentum is $5/2$ and the $2$ upper values are $5/2$ and $7/2$, respectively \cite{Studer}. Thus we have
\[
 \begin{split}
 V_{5/2}\otimes V_{7/2}&=V_1\oplus\ldots\oplus V_6,\\
 V_{7/2}\otimes V_{7/2}&=V_0\oplus\ldots\oplus V_7.
 \end{split}
\]
Rows give ground labels $F$ and columns give upper labels $G$. Red marks indicate $F=G$. The transitions in a single column can be far apart in the measured spectrum.

\begin{center}
\begin{tikzpicture}[x=0.59cm,y=0.48cm, every node/.style={font=\small}]
\foreach \s/\a/\b/\lab in {0/1/6/452,13/0/7/468}{
 \begin{scope}[shift={(\s,0)}]
 \node[font=\normalsize] at (3.5,1.3) {$\lab$ nm};
 \foreach \j in {\a,...,\b}{
  \node at (\j,0) {$\j$};
  \pgfmathsetmacro{\top}{-max(1,\j-1)}
  \pgfmathsetmacro{\bot}{-min(6,\j+1)}
  \draw[sea!19,line width=3mm,line cap=round] (\j,\top)--(\j,\bot);
 }
 \foreach \i in {1,...,6}{
  \node at (\a-1.1,-\i) {$\i$};
  \foreach \j in {\a,...,\b}{
   \pgfmathtruncatemacro{\dij}{abs(\i-\j)}
   \ifnum\dij<2
     \ifnum\dij=0 \fill[rust] (\j,-\i) circle(2.4pt);
     \else \fill[sea] (\j,-\i) circle(2.4pt);\fi
   \else \fill[black!17] (\j,-\i) circle(.65pt);\fi
  }
 }
 \end{scope}}
\end{tikzpicture}
\end{center}

We isolate the combinatorics of these arrays. Multisets below retain their multiplicities, even when $2$ frequencies coincide.

\begin{defn}
Fix $n\geq3$, put $S_j=\{i\in\{1,\ldots,n\}:|i-j|\leq1\}$ and take $e_1<\ldots<e_n$. The $2$ lists are
\[
 X=\biguplus_{j=1}^n\{u_j-e_i:i\in S_j\},\qquad
 Y=\biguplus_{j=0}^{n+1}\{v_j-e_i:i\in S_j\}.
\]
We call the submultiset for one $j$ a block. Only the $2$ lists are observed. The block labels and the labels within blocks are unknown.
\end{defn}

The list sizes are $3n-2$ and $3n$. Each list has $n-2$ triples and $2$ doubles. The longer list has in addition $2$ singletons. An arbitrary translation of a list can be absorbed in its upper energies. Translating the ground ladder and both upper ladders together leaves all the data unchanged.

We write $d_i=e_{i+1}-e_i$ for $1\leq i<n$. Sorting a triple at upper label $j$ in decreasing order gives
\[
 (t,t-d_{j-1},t-d_{j-1}-d_j),\qquad t=u_j-e_{j-1}
\]
in the first list, and likewise in the second. Its $2$ successive differences give the \emph{ordered} pair $(d_{j-1},d_j)$. Knowing only the multiset of absolute differences of the triple would discard this order. We first have to find the triples.

\section{Spectral blocks and spacing words}

$2$ transitions with the same upper level have a frequency difference which is independent of that level. We use this familiar observation simultaneously in both directions. It is convenient to regard the frequencies as a list of occurrences, so that a pair always means $2$ different occurrences.

\begin{defn}
A realization is separated if every equality
\[
 |x-x'|=|y-y'|,\qquad x,x'\in X,\quad y,y'\in Y,
\]
between pair differences has $x,x'$ in one block and $y,y'$ in one block of their respective lists.
\end{defn}

Separation does not require distinct ground spacings. In particular we allow equalities between the length of one ground interval and the sum of $2$ others.

\begin{prop}
For every fixed increasing ground ladder, separation holds off a finite union of proper affine hyperplanes in $(u,v)$. In a separated realization, coinciding occurrences in the same list can only be the $2$ singletons of $Y$.
\end{prop}

\begin{proof}
Resolve the absolute values by choosing a sign. If $2$ upper labels differ on either side, their variables occur with coefficients $1,-1$ up to sign, and do not occur on the other side. This gives a proper hyperplane. If $2$ occurrences coincide, they belong to different blocks. Unless both are singletons, subtract a third entry from one of these blocks. The resulting ground difference occurs in the opposite list too. One realization of this difference uses the $2$ blocks, contrary to separation.
\end{proof}

For a list $Z$ let $\Delta Z$ be the set of its absolute pair differences. Form a graph on the occurrences of $X$ by joining $x,x'$ whenever $|x-x'|\in\Delta Y$. Form the other graph by interchanging the lists.

\begin{thm}\label{block}
In a separated realization the components of each graph are exactly the blocks. Every realization of these same data has the same partition into blocks, up to permutations of indistinguishable occurrences.
\end{thm}

\begin{proof}
A pair in a block comes from $2$ lower indices at distance $1$ or $2$. For $i,i+1$ both lists have the upper labels $i,i+1$. For $i,i+2$ they both have label $i+1$. Hence all edges within each block are present. Separation excludes all other edges.

Now match the occurrences of a second realization to the given ones. All its within-block pairs must be edges, by the first argument. The number of such pairs in each list is fixed at
\[
 3(n-2)+2=3n-4.
\]
This is already the number of edges. Thus the edge sets agree, including the isolated vertices. The second realization was never assumed separated.
\end{proof}

Equivalently, one can test the result from the data alone. If a realization exists and each graph has $3n-4$ edges, then its partition is forced. This version also works when an extra equality occurs between a pair of genuine ground differences.

\begin{cor}
Under separation the intersection $\Delta X\cap\Delta Y$ is the union
\[
 \{d_i:1\leq i<n\}\ \cup\
 \{d_i+d_{i+1}:1\leq i<n-1\}.
\]
If all $2n-3$ values are distinct, the first $n-1$ have multiplicity $2$ in each list of pair differences and the others have multiplicity $1$.
\end{cor}

\begin{proof}
The $2$ choices of upper label for a consecutive pair and the single choice for a pair at distance $2$ exhaust the edges of Theorem \ref{block}.
\end{proof}

The proof gives a practical distinction. Counting equal differences alone may lose information. Keeping the $2$ occurrences that gave each difference recovers the triples, including the direction in which their $2$ spacings have to be read.

To assemble these pairs into a single sequence, write $m=n-1$. Given a word $w=(w_1,\ldots,w_m)$, let $N_a$ count its occurrences of $a$, and let $N_{ab}$ count the indices $i$ with $(w_i,w_{i+1})=(a,b)$. Words having the same counts $N_a,N_{ab}$ are called $2$-abelian equivalent. See Karhum\"aki, Puzynina, Rao and Whiteland \cite{KPRW} for the general theory. In our problem the alphabet is finite, although there is no a priori discretization of the energies.

\begin{thm}\label{word}
Suppose the $2$ lists have a separated realization with ground word $d$. Allow arbitrary real upper energies. The possible ground words are precisely the positive words $2$-abelian equivalent to $d$.
\end{thm}

\begin{proof}
Sort the recovered blocks in decreasing order. Each triple gives an ordered pair, so the triples give all the $N_{ab}$. The doubles give the unordered multiset of endpoints. Write $p_a$ for the multiplicity of $a$ in this multiset. The identities
\[
 2N_a=p_a+\sum_b(N_{ab}+N_{ba}),\qquad
 1_{\{w_1=a\}}=N_a-\sum_b N_{ba}
\]
recover all the letter counts and the initial letter. The analogous identity with the outdegrees recovers the final letter.

Conversely, take a word with the prescribed counts. Set the first ground level equal to zero and form the partial sums. Assign each of the triples in a list to an occurrence of its ordered pair in the word, using every triple once. Do the same for the doubles at the $2$ ends. Place the singletons in the $2$ remaining positions of $Y$. If the assigned block at $j$ has largest frequency $t$, choose its upper energy to be
\[
 t+e_{\min S_j}.
\]
All frequencies in the block now agree, since its consecutive differences agree. The choices in distinct blocks and in the $2$ lists are independent.
\end{proof}

Here is an explicit reconstruction procedure. Form the directed multigraph with $N_{ab}$ arrows from $a$ to $b$. Start at the recovered initial letter and read off the successive vertices of a trail using every arrow once. This gives all the words, with permutations of parallel arrows counted only once. The classical problem of unique decoding from counts of consecutive pairs is studied by Kontorovich and Trachtenberg \cite{KT}. In particular the graph for distinct spacings is just a directed path. There is no reflection ambiguity in this case.

As explained by Karhum\"aki and collaborators \cite{KPRW}, all the solutions are connected by switchings. In the directed walk, exchange $2$ edge-disjoint portions having the same starting letter and the same ending letter, keeping the intervening portion in place. The picture on the right gives the case of $2$ returns to $a$.

\begin{center}
\begin{tikzpicture}[>=stealth, thick, every node/.style={font=\small}]
\foreach \p/\t in {0/a,1/b,2/c,3/d,4/e}
 \node[draw=sea,circle,minimum size=6mm] (n\p) at (1.2*\p,0) {$\t$};
\foreach \p/\q in {0/1,1/2,2/3,3/4} \draw[->,sea] (n\p)--(n\q);
\node at (2.4,-1) {One possible word};
\node[draw=rust,circle] (a) at (9,0) {$a$};
\node[draw=rust,circle] (b) at (7.4,0) {$b$};
\node[draw=rust,circle] (c) at (10.6,0) {$c$};
\draw[->,rust] (a) to[bend left=27] (b);
\draw[->,rust] (b) to[bend left=27] (a);
\draw[->,rust] (c) to[bend left=27] (a);
\draw[->,rust] (a) to[bend left=27] (c);
\node at (9,-1) {$2$ words starting at $a$};
\end{tikzpicture}
\end{center}

In the graph on the right, the $2$ excursions from $a$ can be taken in either order. The extra freedom can persist when the upper levels are ordered as well.

\begin{prop}
For $n=6$ and distinct positive $a,b,c$, there exist separated data with the $2$ ground words
\[
 (a,b,a,c,a),\qquad(a,c,a,b,a)
\]
and with both upper ladders strictly increasing in both realizations.
\end{prop}

\begin{proof}
Give each block its own maximum $t$ in a common open interval shorter than $\min(a,b,c)$. In each list choose the maximum of the left double smaller than all triple maxima, and in the longer list choose the left singleton smaller still. Assign the blocks as in Theorem \ref{word}, keeping the $2$ doubles at their respective ends.

The indices $\min S_j$ increase by one after the first triple. At the left, where these indices coincide, the prescribed ordering of the maxima applies. Thus the resulting upper energies increase in both realizations. The maxima are free in an open set. For either assignment the map from the maxima to the upper energies is a permutation followed by translation. We can avoid the exceptional hyperplanes of both at once.
\end{proof}

A sufficient condition for uniqueness will be useful for physical spacings. Say that $2$ distinct letters interlace if they occur in the order $a,b,a,b$ at $4$ increasing positions, possibly with other letters between them.

\begin{lem}\label{nested}
A word in which every letter occurs at most twice and no $2$ letters interlace is determined by its letter and consecutive-pair counts.
\end{lem}

\begin{proof}
Follow the given word up to the first point where a different trail might take a different outgoing arrow. This must be the first occurrence of a twice visited letter $a$. The part from this visit to the second visit is a closed excursion. Its interior letters cannot occur after the second visit, by the hypothesis on interlacing. The remaining tail does not visit $a$ again. Once the exit to the tail is taken there is therefore no way back to perform the excursion, including when it is a loop. This rules out the first divergence.
\end{proof}

This argument only uses a sufficient condition. For instance a constant word of arbitrary length also has a unique decoding.

\section{The spin Hamiltonian}

We return to the Hamiltonian on $V_J\otimes V_I$. For $I,J\geq1$ let $A,B$ denote the magnetic dipole and electric quadrupole constants in frequency units. With $K_F=F(F+1)-I(I+1)-J(J+1)$ the first-order formula, up to an additive constant, is
\[
 e_F=\frac A2 K_F+
 B\frac{\frac34 K_F(K_F+1)-I(I+1)J(J+1)}
 {2I(2I-1)J(2J-1)} .
\]
This is the convention used for the numerical application. The ordering results in \cite{Ho} allow arbitrary increasing energies in place of this expression.

\begin{prop}
The difference between levels $F$ and $F-1$ is
\[
 e_F-e_{F-1}=F\left(A+
 \frac{3B(F^2-I(I+1)-J(J+1)+1/2)}
 {2I(2I-1)J(2J-1)}\right)
\]
whenever both labels occur.
\end{prop}

\begin{proof}
Use $K_F-K_{F-1}=2F$ and $K_F+K_{F-1}+1=2F^2-2I(I+1)-2J(J+1)+1$ in the quadratic difference.
\end{proof}

In particular the gap word has a special shape, even when it fails to increase. It consists of the values of $\alpha F+\beta F^3$ on a progression of positive arguments.

\begin{thm}\label{cubic}
In the $2$-list model with separation, suppose the positive ground spacings are values of $p(x)=\alpha x+\beta x^3$ at consecutive positive arguments of step $1$. Then the ground ladder is determined up to translation among all increasing ladders.
\end{thm}

\begin{proof}
If $\beta=0$ the spacings are distinct. Otherwise the second difference is $6\beta x$ and has constant strict sign. After changing signs for the purpose of comparing letters, we have a strictly convex sequence. An equal pair has all intervening values strictly below it. There are at most $2$ occurrences of any value. Interlacing equal pairs would give both $a<b$ and $b<a$. Apply Lemma \ref{nested} and Theorem \ref{word}.
\end{proof}

The hypothesis on the $2$ arrays can also be varied. For an electric dipole transition with $|J'-J|\leq1$, the $2$ ends of the interval of upper labels move by at most one unit from the ends of the ground interval. The labels of the interior triples are therefore still available. We record explicitly what is needed for the word argument.

\begin{prop}
Allow either list to have any known subset of the $2$ end doubles and additional prescribed singleton blocks. Suppose each interior triple occurs once in each list and no other nonsingleton blocks occur. For separated data the possible words are exactly the Euler trails of the common directed graph whose endpoint letters give the prescribed double multisets in each list. In particular distinct gaps suffice for uniqueness.
\end{prop}

\begin{proof}
Every interval of one or $2$ steps occurs in a triple since $n\geq3$. The edge count in Theorem \ref{block} changes to $3(n-2)$ plus the number of doubles in the respective list. The argument still recovers the blocks. Any permitted trail realizes them by translation. A directed path with distinct vertices has only one initial vertex from which all arrows can be traversed.
\end{proof}

The exclusion of $0\to0$ can change a boundary double into a singleton. An angular zero in an interior triple needs separate treatment. The extension above is conditional on the actual support.

Finally, in a magnetic field the model of \cite{Ho} adds $b(gJ_z-rI_z)$ to $D$. For strictly increasing $e_F$, $b,g>0$ and $r\geq0$, the ground projection there is $M=I-J$. It is $-4$ for $^{165}{\rm Ho}$ and $1$ for $^{147}{\rm Pm}$. The inverse problem here supplies the zero-field input to such an analysis. The optical upper energies are additional unknowns.

\section{Losses in one or both spectra}

A missing line means an unknown deleted occurrence. We retain the identities of the $2$ lists. To begin with, we make no order assumption on either upper ladder.

\begin{thm}\label{single}
Suppose the full data are separated. If one list is complete and at most one line is lost from the other, the set of possible ground words is unchanged, allowing arbitrary upper energies.
\end{thm}

\begin{proof}
Draw the graph of Section 2 on the complete list, using only the observed part of the other list. Every consecutive ground difference still has a witness in the latter, since the $2$ witnesses use disjoint occurrences. Hence every block in the complete list is connected along its sorted entries. There are no edges between blocks.

The blocks of a competitor are also connected in this graph by the same $2$-witness argument. They refine the true partition. The $2$ partitions have the same number of blocks and hence coincide. The complete list alone now gives all the consecutive pairs and the $2$ ends. Conversely every word for the original data remains possible after the deletion.
\end{proof}

The proof also works if all deletions, in both the true and the competing realizations, preserve a witness for every elementary spacing in the damaged list. With $2$ arbitrary deletions on one side the conclusion can fail.

\begin{prop}
There are separated data with distinct ground spacings for which deleting $2$ lines of $Y$ leaves $X$ complete and the first ground spacing undetermined.
\end{prop}

\begin{proof}
Choose $a=e_2-e_1>0$, $b=u_1-u_2>0$ with $a\ne b$. Put $x=u_2-e_2$. The $4$ lines with both indices at most $2$ in $X$ are
\[
 x,\quad x+a,\quad x+b,\quad x+a+b.
\]
Exchange $a,b$ keeping $e_2,u_2$ fixed. These $4$ lines are permuted and no other entry of $X$ changes. In $Y$ delete the lines from $i=1$ at $j=1,2$ and adjust $v_0$ to preserve the singleton. The original parameters can be chosen in an open set avoiding all accidental equalities.
\end{proof}

For increasing upper energies we use rectangles. Write $w_j$ for the upper energies in the core columns $1,\ldots,n$ of the complete list. The square on indices $i,i+1$ has the form
\[
 \begin{pmatrix}
 z_i & h_i\\
 l_i & z_{i+1}
 \end{pmatrix}
 =
 \begin{pmatrix}
 w_i-e_i & w_{i+1}-e_i\\
 w_i-e_{i+1}&w_{i+1}-e_{i+1}
 \end{pmatrix}.
\]
Thus $z_i+z_{i+1}=h_i+l_i$. If both ladders increase, $l_i$ is the smallest entry and $h_i$ the largest.

\begin{defn}
A complete list is regular if its entries are distinct and the only $4$-element subsets admitting an equality of $2$ disjoint pair sums are the $n-1$ rectangles just displayed.
\end{defn}

Regularity is generic when both ladders vary. An identity of pair sums requires matching multisets of rows and of columns. $4$ distinct cells must then form a rectangle. Only consecutive rows have $2$ common columns, with the same indices. All other equalities lie on proper hyperplanes.

There is a symmetry of the square core. Exchange the ground and upper ladders, change both signs and read both ladders backward to keep them increasing. The next result says that this accounts for every ambiguity under regularity.

\begin{thm}\label{rect}
For a regular complete list with increasing ground and core upper energies, put $p_i=w_{i+1}-w_i$. The only ground words with these orders are
\[
 (d_1,\ldots,d_{n-1}),\qquad (p_{n-1},\ldots,p_1)
\]
for $X$ or for the core of $Y$. Full upper ordering in $Y$ also requires that the unused entries fit below the first diagonal and above the last, respectively. This condition suffices.
\end{thm}

\begin{proof}
Any competing array contributes $n-1$ different rectangles. By regularity it uses all the observed ones. $2$ consecutive rectangles intersect in their shared diagonal entry, and nonconsecutive rectangles are disjoint. The intersection graph is a path. Choose one of its $2$ orientations. The interior diagonal entries are fixed by the intersections. At the ends the other middle entry in the ordered rectangle is the remaining diagonal. In this way even a path of $2$ rectangles suffices.

For the chosen orientation read
\[
 d_i=z_i-l_i,\qquad p_i=z_{i+1}-l_i.
\]
Reversing the path exchanges these formulas and reverses the order. For existence of the reversed core take
\[
 e'_i=-w_{n+1-i},\qquad w'_j=-e_{n+1-j}.
\]
This permutes the same core frequencies. In $Y$ the remaining entries must be $v_0-e_1<z_1$ and $v_{n+1}-e_n>z_n$. These are the only restrictions on the $2$ outside columns.
\end{proof}

The preceding procedure uses $4$-term relations within one list. The other list now has only to select an orientation.

\begin{thm}\label{loss}
Assume separation of the $2$ complete lists and regularity of the one that will be retained. Require its core upper energies to be increasing in every model. After any $2n-3$ or fewer erasures in the other list, the increasing ground ladder is uniquely determined up to translation. The bound is sharp even if both upper ladders must be increasing.
\end{thm}

\begin{proof}
After the stated losses the damaged list contains more occurrences than upper labels. Every assignment of this list therefore puts $2$ of its observed entries into a common block. Their distance must be a spacing or a sum of $2$ consecutive spacings in the proposed word. For the reversed word of Theorem \ref{rect} every such number equals $|w_j-w_k|$ with $1\leq |j-k|\leq2$. These upper labels have a common lower index, so the complete list realizes this distance with different upper labels. Its presence in the other list contradicts separation.

For sharpness let just one entry survive in each block of the damaged list. This costs $2n-2$ deletions. Given either proposed ground ladder, assign these values in increasing order to the upper labels in increasing order. Use the smallest allowed lower index in each block. These indices are weakly increasing, so the resulting upper energies are strictly increasing. If $Y$ is the complete list, choose its $2$ singleton frequencies initially below both end diagonals and above both end diagonals, respectively. Both orientations then pass the test. The strict constraints leave an open set on which we can impose regularity, separation and distinctness of the $2$ words.
\end{proof}

For $^{147}{\rm Pm}$, Theorem \ref{loss} guarantees recovery with $9$ surviving lines at $468$ nm if the $452$ nm list is complete, or $7$ at $452$ nm in the opposite case. These are uniform guarantees. For the nominal constants of Section 6, the complete $468$ nm list alone suffices when its entire upper ladder is increasing.

We now allow losses in both spectra. Even if each list loses only one line, a different obstruction arises.

\begin{prop}\label{rotation}
For $n\geq4$ one unknown missing line in each list can prevent recovery even with distinct spacings, strictly increasing upper energies and separated complete data.
\end{prop}

\begin{proof}
Write the word as $(a_1,\ldots,a_m)$ with distinct positive letters, $m=n-1$. In each list remove the highest frequency in the first triple. The intact triples now give the consecutive pairs of $(a_2,\ldots,a_m)$, and the $3$ doubles have differences
\[
 a_1,\quad a_2,\quad a_m.
\]
Start instead from $(a_2,\ldots,a_m,a_1)$ and remove the lowest frequency of the last triple in each list. Exactly the same shapes remain.

For clarity, assign independent maxima to the surviving shapes, all in an interval shorter than the least spacing. In each list put the maximum of the double $a_2$ below that of the first intact triple. In $Y$ put the left singleton below both doubles $a_1,a_2$. These strict constraints are compatible. To obtain the upper energies, add to each surviving maximum the ground energy at its smallest surviving index. Those indices increase except for ties at the left, where the conditions just imposed give the right order in both models. In the first model the double left over from the first triple starts at index $2$, the same as the next intact triple. In the second model the last damaged triple has retained its original first index. Thus the $2$ upper ladders can be made increasing. Generic choices of the maxima give separation as in Section 2.
\end{proof}

For the nominal promethium constants the spacings themselves increase. This extra order rules out the rotation, and in fact suffices for recovery. We give the details because an erased middle entry can leave a difference which is the sum of $2$ spacings.

\begin{thm}\label{both}
Let $n\geq4$. Suppose the original complete lists are separated. Among realizations with strictly increasing positive spacings, the ground word is determined after at most one deletion per list. With $2$ deletions per list this need no longer hold.
\end{thm}

\begin{proof}
If either list is complete, use Theorem \ref{single}. Otherwise fix a competing realization of the $2$ reduced lists. We draw the $2$ shared-difference graphs on the surviving occurrences. Edges can only join members of a single true block, by separation of the original data.

Every consecutive ground pair in the competing realization still has a witness in each list. Every surviving competitor block is thus connected in its graph except possibly a triple deprived of its middle occurrence. The outer pair of such a triple has a witness in the opposite list unless an outer occurrence of that same triple was removed there. In particular, if some competitor block in $X$ is disconnected, the competitor in $Y$ has lost an extreme of a triple and all its blocks are connected.

Choose $X$ whenever all its competitor blocks are connected, and $Y$ otherwise. In the chosen list the surviving competitor partition refines the surviving true partition. For $X$ both have $n$ parts. In the second case the competitor has $n+2$ parts in $Y$ and the truth has $n+2$ or $n+1$. We first consider equality of the partitions.

If all triples are intact they give all the gaps. Otherwise there are $n-3$ intact triples and $3$ doubles, ignoring singletons. Since the gaps increase, the ordered pairs in the triples form a path with one edge removed. If $2$ paths with edges remain, all gaps occur and sorting them suffices. If only one path has edges, write its vertices as $x_1<\ldots<x_{m-1}$. The missing gap is either $a<x_1$ or $z>x_{m-1}$. The $3$ double differences are respectively
\[
 \begin{array}{ll}
 \{a,x_{m-1},u\},&u\in\{a,x_1,a+x_1\},\\
 \{x_1,z,u\},&u\in\{x_{m-1},z,x_{m-1}+z\}.
 \end{array}
\]
A value below $x_1$ identifies the first case and the minimum is $a$. Otherwise the least value above $x_{m-1}$ is $z$.

In the remaining case the true $Y$ lost a singleton and one true block has split into $2$ competitor blocks. The competitor lost an extreme of a triple. Thus it has one fewer intact triple, so the split must be a triple split into a double and a singleton. The other true triples and both original doubles remain intact. Together they contain every true elementary gap, since each occurred twice in the full list. All their successive differences are elementary competitor gaps too. The $2$ sets of $m$ distinct gaps agree, and sorting finishes the proof.

For sharpness delete the $2$ occurrences from $i=1$ at $j=1,2$ in each list. Change $e_1$ by a small amount and change $v_0$ by the same amount. No surviving line changes. Strict orders and separation persist for sufficiently small changes.
\end{proof}

For an explicit decoder under the hypotheses of Theorem \ref{both}, use $X$ unless its graph has $2$ isolated vertices. Indeed, a disconnected damaged triple is the only way to produce $2$ such vertices in $X$. In that case use $Y$, where all surviving blocks are connected. The equal-partition part of the proof then reads the gaps from the components.

\section{Stability modulo translation}

We measure errors on individual component positions. For lists of the same size use the bottleneck distance, the least possible largest absolute difference over bijections of their occurrences. Sorting both lists in the same order realizes this distance. Indeed, uncrossing $2$ matched pairs cannot increase their largest discrepancy. For a pair of lists take the maximum of the $2$ distances. Offsets can be chosen separately before making this comparison.

For a fixed separated pair define $\Delta$ to be the minimum of
\[
 \big|\,|x-x'|-|y-y'|\,\big|
\]
over pairs for which at least one of the $2$ pairs uses different upper indices. Let $\gamma$ be the smallest distance between distinct values of the ground spacings, with $\gamma=\infty$ for a constant word. Both margins are positive. For $h_i=\widetilde e_i-e_i$,
\[
 q(e,\widetilde e)=\min_c\max_i|h_i-c|=\tfrac12(\max_i h_i-\min_i h_i).
\]
The optimum translation is the midpoint of the extreme errors.

\begin{thm}\label{stable}
Consider complete separated data whose word is uniquely determined by its letter and consecutive-pair counts. If a second model with increasing ground energies matches both lists within $\varepsilon$ and $4\varepsilon<\min(\Delta,\gamma)$, then
\[
 \|\widetilde d-d\|_\infty\leq2\varepsilon,\qquad
 q(e,\widetilde e)\leq\left\lceil\frac{n-1}{2}\right\rceil\varepsilon .
\]
Both factors are best possible, even locally.
\end{thm}

\begin{proof}
Transport the second model to the original occurrences by a matching. Each pair within one of its blocks has an equal difference in the other list. On returning to the original positions these $2$ distances differ by at most $4\varepsilon$. The definition of $\Delta$ forces both into original blocks. The edge count in Theorem \ref{block} now identifies the partitions.

Sort the matched blocks internally. Each occurrence of a competitor spacing is within $2\varepsilon$ of a true spacing. All occurrences of one competitor spacing must receive the same true value because of $\gamma$. Replacing each by that value gives the original consecutive-pair counts and end multiset. The resulting word is therefore $d$.

$2$ ground indices at distance at most $2$ occur together in some competitor block. Their matched ground span in the original block is now the correct one, even if some spacings repeat. Comparing its $2$ ends gives
\[
 |h_i-h_j|\leq2\varepsilon\qquad (|i-j|\leq2).
\]
The largest number of steps needed, allowing steps of size $1$ or $2$, is $\lceil(n-1)/2\rceil$. Use the formula for $q$.

For equality take $h_i=2\varepsilon\lfloor i/2\rfloor$ with indices starting at $1$. Move each upper energy by the midpoint of the largest and smallest $h_i$ in its block. These extremes differ by at most $2\varepsilon$, so the line errors are at most $\varepsilon$. Both bounds are attained. Arbitrarily small positive $\varepsilon$ are allowed.
\end{proof}

One can also work with observations which need not form an exact spectrum. Here is a direct procedure for the same local problem.

\begin{prop}
Suppose the hypotheses on the true word in Theorem \ref{stable} hold, each line is measured to within $\delta$ and $8\delta<\min(\Delta,\gamma)$. Joining pairs when the opposite list contains a difference within $4\delta$ recovers the true blocks. A ground estimate can be constructed with error at most $\lceil(n-1)/2\rceil\delta$ modulo translation.
\end{prop}

\begin{proof}
All true edges survive the test and every other candidate misses it. Sort each block. Group consecutive differences within $4\delta$ of one another. This recovers exactly the classes of equal spacings. Read the unique word on these classes and place the measured triples accordingly. Use triples starting at $1,3,5,\ldots$ to cover the indices, aligning the last point of one with the first of the next. If a final step of length one is required, use the right double. The error oscillation on each piece is at most $2\delta$. Summing these oscillations proves the estimate. The constructed ladder is weakly increasing, and strictly so if $2\delta<\min_i d_i$.
\end{proof}

The factor $4$ in the matching test comes from comparing $2$ differences, each with $2$ endpoints. A small accidental discrepancy can make this test restrictive. The complete assignment contains much more information, as the next calculation illustrates.

\section{Hyperfine data for promethium-147}

We use the angular labels in Figure 3 and the constants in Table 2 of Studer and collaborators \cite{Studer}, with their combined ground value of $A$. Here are all our inputs. The entries in the last $2$ columns are in MHz.

\begin{center}
\begin{tabular}{lcrr}
\toprule
Electronic level & $J$ & $A$ & $B$\\
\midrule
Ground $4f^56s^2\,{}^6H^{\rm o}_{5/2}$ & $5/2$ & $619.9$ & $-407$\\
Upper at $452$ nm & $5/2$ & $500.0$ & $-119$\\
Upper at $468$ nm & $7/2$ & $438.2$ & $-48$\\
\bottomrule
\end{tabular}
\end{center}

The separate ground dipole fits gave $620.3$ and $619.4$ MHz. We use the combined $619.9(7)$ and the shared $-407(18)$ MHz for the quadrupole term. Studer and collaborators used the reference isotope to constrain quadrupole ratios for the others. Our reconstruction uses no such ratios. We take the central decimals as exact and do not refit ion counts.

We first check the support. The angular strength, up to a common factor for a given transition, is given by the recoupling formula
\[
 s_{FG}=(2F+1)(2G+1)
 \begin{Bmatrix}J&F&I\\G&J'&1\end{Bmatrix}^{\!2},
 \qquad I=7/2,\quad J=5/2.
\]
Here $J'$ is the upper electronic angular momentum. We use the $6j$ convention of Varshalovich, Moskalev and Khersonskii \cite{VMK}.

\begin{prop}
All $16+18$ angular strengths are positive. Their extrema in the normalization above are
\[
 \begin{array}{c|cc}
 &\min s_{FG}&\max s_{FG}\\ \hline
 452\ {\rm nm}&1/252\ (2\to2)&65/36\ (6\to6)\\
 468\ {\rm nm}&1/48\ (6\to5)&15/8\ (6\to7)
 \end{array}
\]
and the strengths sum to $8$ in each list.
\end{prop}

\begin{proof}
For the off-diagonal entries or $J'=J+1$, one triangle containing spin $1$ is saturated. The Racah sum has one term. For $J'=J$ and $F=G$ the diagonal factor can vanish only at $F(F+1)=I(I+1)-J(J+1)=7$, which has no integer solution. To give the arithmetic for the extrema, the following are the strengths multiplied by $12600$ on the left and $336$ on the right, with missing entries indicated by a dash.
\[
 \begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{452\ {\rm nm}}&\multicolumn{3}{c}{468\ {\rm nm}}\\
 F & F-1&F&F+1 & F-1&F&F+1\\ \hline
 1&-&2250&4050 &42&81&45\\
 2&4050&50&6400 &45&125&110\\
 3&6400&875&7425 &40&154&198\\
 4&7425&4563&6912 &30&162&312\\
 5&6912&11638&4550 &18&143&455\\
 6&4550&22750&- &7&91&630
 \end{array}
\]
Each row follows by substituting $F$ and $G$ in the displayed symbol. The script \texttt{strengths.py} evaluates the same squares exactly.
\end{proof}

These are angular weights. Detected intensities also depend on preparation, polarization and the ionization scheme. In particular the lightest angular component of the first list carries only $1/2016$ of its total weight.

The ground formula simplifies to
\[
 d_{F-1}=F\left(A+\frac{F^2-24}{140}B\right),
 \qquad F=2,\ldots,6.
\]
Take $e_1=0$ and use units of $1/980$ MHz for the integer calculation. Subtract the minimum of each list and rank its entries from largest to smallest, starting at $1$. We obtain the following blocks.

\begin{center}
\begin{tabular}{crrcc}
\toprule
$j$ & $980(e_j-e_1)$ & $d_{j-1}$ (MHz) & $452$ nm ranks & $468$ nm ranks\\
\midrule
$0$ & & & & $7$\\
$1$ & $0$ & & $6,10$ & $5,11$\\
$2$ & $1328964$ & $1356.086$ & $4,7,12$ & $1,8,13$\\
$3$ & $3279675$ & $1990.521$ & $2,8,14$ & $2,10,15$\\
$4$ & $5800851$ & $2572.629$ & $1,9,15$ & $3,12,17$\\
$5$ & $8824116$ & $3084.964$ & $3,11,16$ & $4,14,18$\\
$6$ & $12264000$ & $3510.086$ & $5,13$ & $6,16$\\
$7$ & & & & $9$\\
\bottomrule
\end{tabular}
\end{center}

The program \texttt{model.py} gives the shifted integer lists in descending order.
\[
\begin{array}{rrrrrr}
\multicolumn{6}{l}{980(X-\min X)}\\
6538490&6502545&6463149&6324024&6319908&5310704\\
4995060&4551834&4017314&3981740&3439884&3044349\\
2880024&2030658&994049&0&&\\[3pt]
\multicolumn{6}{l}{980(Y-\min Y)}\\
7085808&7055712&6832345&6463149&6218296&6011700\\
5784060&5756844&5557708&5105001&4889332&4311169\\
3806133&3439884&2583825&2571816&1287904&0
\end{array}
\]
The $2$ lists have $110$ and $143$ distinct positive differences. The $9$ common values are the $5$ elementary spacings, twice each, and their $4$ consecutive sums, once each. Thus the $2$ graphs each have $14$ edges. In particular they recover the blocks without using the input constants. The singleton ranks $7,9$ in $Y$ are shown with their nominal labels. They can be interchanged even for ordered upper energies.

\begin{prop}
For the nominal data, the full $468$ nm list by itself determines the ground energies among models with increasing ground and upper energies.
\end{prop}

\begin{proof}
Enumerating the $4$-element subsets and testing whether the $2$ extremes sum to the $2$ middle entries gives exactly $5$ rectangles. All levels increase in the nominal model. The $2$ unused entries have ranks $7,9$, while the first and last diagonals have ranks $5,16$. Both unused entries lie strictly between the $2$ diagonals. Reversal would require one below the smaller diagonal and one above the larger. Apply Theorem \ref{rect}.
\end{proof}

For the original $2$-list problem the smallest accidental discrepancy $\Delta$ is $371/980$ MHz. For example, in integer units the difference of ranks $2,10$ in $X$ is $2520805$, while that of ranks $3,12$ in $Y$ is $2521176$. Exhaustion over the $2$ sets of pairs gives the minimum. The script \texttt{reconstruct.py} checks this calculation, all $34$ single erasures and, using increasing spacings, all $288$ choices of one erasure per list.

If the $2$-constant model is adopted after reconstruction, the first and last spacings already give
\[
 A=\frac{9d_1+5d_5}{48},\qquad B=\frac{35(d_5-3d_1)}{48}.
\]
The middle $3$ spacings then test the model. The following section allows all $5$ spacings to vary independently.

\section{An exact stability radius}

Take complete lists with arbitrary competing upper energies. If a column on indices $a,\ldots,b$ receives nominal entries $t_a,\ldots,t_b$, we may sort them in decreasing order by uncrossing. This eliminates the unknown upper energy as follows.

\begin{lem}\label{strip}
The column admits an upper energy giving error at most $\varepsilon$ if and only if
\[
 |(\widetilde e_j-\widetilde e_i)-(t_i-t_j)|\leq2\varepsilon
 \qquad(a\leq i<j\leq b).
\]
The optimum upper energy is the midpoint of the extreme values of $t_i+\widetilde e_i$ over the column.
\end{lem}

\begin{proof}
A common number must lie within $\varepsilon$ of each of the values $t_i+\widetilde e_i$. This is equivalent to their range being at most $2\varepsilon$, which gives the displayed inequalities.
\end{proof}

For a proposed assignment of the $2$ lists let $C_{ij}$ collect the nominal differences $t_i-t_j$ over columns containing both indices, $i<j$. We use $j-i=1,2$ only. For a one-step interval there are $4$ values, and for a $2$-step interval there are $2$. By Lemma \ref{strip} a necessary condition is
\[
 \max C_{ij}-\min C_{ij}\leq4\varepsilon.
\]
We will retain even assignments which pass this test but have no compatible ground ladder.

\begin{defn}
For an assignment and a reference ladder $e$, make a directed graph on the ground indices. For $i<j\leq i+2$ draw the arrows according to
\[
 \begin{split}
 i\to j&\quad\text{if }\min C_{ij}\leq e_j-e_i,\\
 j\to i&\quad\text{if }\max C_{ij}\geq e_j-e_i.
 \end{split}
\]
Both arrows can occur for one interval. The diameter is the maximum directed shortest path length, taken to be infinite for a disconnected ordered pair.
\end{defn}

One-sided information about a span can thus shorten a directed path.

\begin{lem}\label{diam}
If the assignment is realized within $\varepsilon$ and the graph has diameter $k$, then $q(e,\widetilde e)\leq k\varepsilon$. If all consecutive vertices are joined in both directions, every elementary spacing has error at most $2\varepsilon$.
\end{lem}

\begin{proof}
For $h_i=\widetilde e_i-e_i$ each arrow $i\to j$ gives $h_j-h_i\leq2\varepsilon$ by Lemma \ref{strip}. Sum along directed paths and take half the largest difference.
\end{proof}

We give the finite part of the proof separately. In the next lemma all frequencies and energies are in units of $1/980$ MHz. Entries are indexed by rank, including when their values happen to agree.

\begin{lem}\label{enum}
Use the $2$ integer lists and the reference ladder of Section 6. Exactly $232$ assignments of the doubles and triples satisfy
\[
 \max C_{ij}-\min C_{ij}\leq152315
\]
on all the indicated intervals. Every one has directed diameter $3$ and both arrows for each consecutive pair. Here the $2$ unused entries in the longer list are left unordered.
\end{lem}

\begin{proof}
We detail the enumeration. For each $3$-element subset of ranks in a list, let $t_1>t_2>t_3$ be its entries and store the $3$ differences
\[
 (t_1-t_2,t_2-t_3,t_1-t_3).
\]
Choose one such subset in each list. The $560\cdot816$ choices give the initial search. Retain the pair if corresponding coordinates differ by at most $W=152315$. Store for each coordinate the interval between the $2$ values, together with the $2$ sets of used ranks.

Append a retained pair of triples to a sequence if the new ranks are unused in their respective lists and the previous second interval together with the new first interval has total range at most $W$. Replace these $2$ intervals by their hull. The third coordinates correspond to spans of length $2$ and are never merged. Stop after $4$ pairs of triples.

In each list choose an unused pair for the first double and then a disjoint unused pair for the last double. Extend the first and last one-step intervals by the corresponding $2$ observed differences, again rejecting ranges larger than $W$. Every choice in this procedure is ordered by the proposed upper labels. Thus it counts assignments without an extra permutation factor. The counts are
\[
 \begin{array}{c|rrrr|r}
 \text{number of triple pairs}&1&2&3&4&\text{with doubles}\\ \hline
 \text{survivors}&1838&33902&99265&26752&232 .
 \end{array}
\]

For each survivor write $[l_{ij},r_{ij}]$ for the final intervals. Compare their endpoints with the $9$ reference spans using the $2$ arrow tests. Start a $6$ by $6$ matrix with diagonal $0$, entries $1$ on arrows, and $9$ elsewhere. For each $k=1,\ldots,6$ replace
\[
 D_{ij}\longleftarrow\min(D_{ij},D_{ik}+D_{kj})
\]
for all $i,j$. In all $232$ cases the largest entry is $3$, and the $10$ entries immediately above and below the diagonal are $1$. These integer computations are implemented in \texttt{joint.py} and \texttt{radius.py}. For the join one may group intervals by the integer part of $l/(W+1)$ for their left endpoint $l$. Only equal or consecutive groups can pass the range test, since $2$ left endpoints then have to differ by at most $W$.
\end{proof}

We return to MHz to state the result.

\begin{thm}\label{radius}
Let $\rho=38079/980$ MHz. For the nominal data, every competing model within $\varepsilon<\rho$ satisfies
\[
 \|\widetilde d-d\|_\infty\leq2\varepsilon,\qquad
 q(e,\widetilde e)\leq3\varepsilon .
\]
The $2$ factors and the common open radius are sharp.
\end{thm}

\begin{proof}
Use a matching and sort each matched block. In integer units the range of each $C_{ij}$ is strictly below $4\cdot38079=152316$. All the entries in $C_{ij}$ come from the nominal lists and are integers, even for a real competitor. Lemmas \ref{enum} and \ref{diam} prove the bounds. The perturbation in Theorem \ref{stable} gives sharpness of the $2$ factors.

For the converse, still in integer units, use the alternative ladder
\[
 \widetilde e=(0,1322697,4282995,7710870,7799037,9767835).
\]
The following table assigns ranks in the $2$ nominal lists. The width in a column is the range of $t_i+\widetilde e_i$ in Lemma \ref{strip}.

\begin{center}
\begin{tabular}{ccrcr}
\toprule
$j$ & $X$ ranks & Width & $Y$ ranks & Width\\
\midrule
$0$ & & & $3$ & $0$\\
$1$ & $5,7$ & $2151$ & $5,11$ & $6267$\\
$2$ & $6,9,15$ & $62967$ & $9,12,17$ & $76158$\\
$3$ & $4,11,16$ & $76158$ & $4,14,18$ & $74976$\\
$4$ & $3,12,13$ & $76158$ & $6,15,16$ & $76158$\\
$5$ & $1,2,8$ & $70309$ & $1,2,10$ & $76158$\\
$6$ & $10,14$ & $17716$ & $7,13$ & $9129$\\
$7$ & & & $8$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

Each width is at most $76158$. The midpoints give a model within $38079$ units. The fourth gap changes from $3023265$ to $88167$, and the oscillation of $\widetilde e-e$ is $4406184$. These violate the respective bounds $76158$ and $6\cdot38079$ for the gap error and the oscillation.
\end{proof}

Here are the $2$ ground ladders, aligned at the first level.

\begin{center}
\begin{tikzpicture}[x=1.84cm,y=.285cm,>=stealth]
 \foreach \y in {0,3,6,9,12}{
   \draw[black!14] (.75,\y)--(6.25,\y);
   \node[left,font=\small] at (.7,\y) {$\y$};}
 \node[left,font=\small] at (.7,13.2) {GHz};
 \foreach \x in {1,...,6} \node[below] at (\x,-.15) {$\x$};
 \draw[sea,very thick] plot[mark=*,mark size=2pt] coordinates
 {(1,0) (2,1.35609) (3,3.34661) (4,5.91924) (5,9.00420) (6,12.51429)};
 \draw[rust,thick,dashed] plot[mark=square,mark size=2.3pt] coordinates
 {(1,0) (2,1.34969) (3,4.37040) (4,7.86823) (5,7.95820) (6,9.96718)};
 \node[sea,anchor=west,font=\small] at (6.1,12.5) {Nominal};
 \node[rust,anchor=west,font=\small] at (6.1,9.9) {Alternative};
\end{tikzpicture}
\end{center}

The alternative upper ladders need not increase. Requiring monotonicity or a $2$-constant Hamiltonian for the competitors changes the admissible set. We determine the new radii in Section 8.

\begin{cor}
If both ground ladders in Theorem \ref{radius} have the $2$-constant form of Section 6, the inferred constants satisfy
\[
 |\widetilde A-A|\leq 7\varepsilon/12,\qquad
 |\widetilde B-B|\leq 35\varepsilon/6
\]
for the same range of errors.
\end{cor}

\begin{proof}
Substitute the bounds for $d_1,d_5$ into the $2$ endpoint formulas of Section 6 and use the triangle inequality.
\end{proof}

If observations are within $\delta$ of the nominal pair and a candidate fits within $\delta$, use $\varepsilon=2\delta$ provided $2\delta<\rho$. Section 8 relates errors in the constants to this nominal radius.

\section{Constraints on upper levels}

How much information is lost by allowing arbitrary upper energies? For the nominal lists of Section 6, consider $2$ possible restrictions on the competitors. We keep the lower energies strictly increasing and leave their $5$ gaps independent. In the first problem each upper ladder must increase. In the second it must come from the Hamiltonian of Section 3, with independent constants for the $2$ ladders. Thus on putting $T_j=j(j+1)/2$ we have
\[
 u_j=c_X+a_XT_j+b_XT_j^2,\qquad
 v_j=c_Y+a_YT_j+b_YT_j^2.
\]
Indeed $K$ is affine in $T_j$ and the quadrupole coefficient is quadratic with nonzero leading term. Both offsets are immaterial. This second problem imposes no order on the upper levels.

\begin{thm}\label{ordered}
For the simultaneous conclusions
\[
 \|\widetilde d-d\|_\infty\leq 2\varepsilon,\qquad
 q(e,\widetilde e)\leq3\varepsilon
\]
the largest open radii, in MHz, for increasing and for $2$-constant upper ladders are respectively
\[
 \rho_o=\frac{190305}{3920},\qquad
 \rho_h=\frac{18879309}{321440}.
\]
The second value is unchanged if one also requires increasing upper ladders. In each case the spacing bound fails at the endpoint, even with strictly increasing ground spacings.
\end{thm}

We first establish the finite tests for the $2$ lower bounds. The input lists are the shifted integer lists of Section 6, in units of $1/980$ MHz. Write $t_{ij}$ for the nominal entry assigned to a transition from $i$ to $j$ in one of the lists. Equal predicted frequencies may be put in any order. Sorting an entire list by predicted frequency minimizes the largest error, by uncrossing. Within a column $j$ ranks therefore increase with $i$. For increasing upper ladders they also decrease with $j$ in a fixed row $i$.

\begin{lem}\label{ordercount}
At range cutoff $W=190304$, with the row inequalities imposed, there are $506$ choices of the doubles and triples passing the range tests of Section 7 and admitting the $2$ remaining ranks in the required order along their rows. Each has both arrows between consecutive vertices and directed diameter $3$.
\end{lem}

\begin{proof}
In the enumeration of Lemma \ref{enum}, compare consecutive blocks on the $2$ rows they share. Each of the last $2$ ranks of the left block must exceed the corresponding one of the first $2$ ranks of the right block. Test this in both lists, also when joining a double to a triple. Among the $2$ unused ranks of $Y$, give the larger to column $0$ and the smaller to column $7$. This makes both remaining row inequalities easiest to satisfy. Count the choices of the other blocks only once. The counts before and after the endpoint tests are
\[
 \begin{array}{c|rrrr|r}
 \text{triple pairs}&1&2&3&4&\text{complete}\\ \hline
 \text{survivors}&2819&62295&221418&60863&506 .
 \end{array}
\]
On each final graph test both arrows for the $5$ gaps. Starting from each vertex, adjoin all outgoing neighbors $3$ times. All $6$ vertices are reached in every test. Fewer steps cannot connect $1$ to $6$.
\end{proof}

For the second calculation put $H=18879309$. We use the larger cutoff $W=[H/82]=230235$ and remove the row inequalities. For $j<k$ in a common row the lower energy cancels. In our integer units a necessary test at error $H/328$ is therefore
\[
 \left|\frac{t_{ik}-t_{ij}}{T_k-T_j}-a-b(T_k+T_j)\right|
 \leq\frac{2H}{328(T_k-T_j)} .
\]
Use one pair $a,b$ per list. These thin strips in the plane give a particularly small remaining problem.

\begin{lem}\label{hcount}
There are $480$ assignments passing the range and strip tests, counting the placements of the singletons. Of these, $472$ have both arrows for each gap and diameter $3$. Each of the other $8$ has error at least $H/328$ in integer units for any $2$-constant upper ladders.
\end{lem}

\begin{proof}
Write a strip as $l_p\leq a+bz_p\leq r_p$. At fixed $b$ the intervals for $a$ have a common point exactly when they intersect pairwise. Thus intersect the one-dimensional conditions
\[
 l_p-r_q\leq b(z_p-z_q)\leq r_p-l_q
\]
over all pairs, testing zero differences directly. All endpoints are rational. Use both placements of the singletons before applying this test to the longer list. The enumeration now gives
\[
 \begin{array}{c|rrrr|rr}
 \text{triple pairs}&1&2&3&4&\text{complete}&\text{strips}\\ \hline
 \text{survivors}&4264&337479&4494005&4959512&37638&480 .
 \end{array}
\]
Apply the same graph test to the survivors. The $8$ exceptions have the following entries in common. A subscript gives the lower and upper indices, in that order.
\[
 \begin{array}{c|rrrrrrr}
 \text{cell}& X_{11}&X_{32}&X_{33}&X_{43}&X_{45}&Y_{12}&Y_{32}\\ \hline
 \text{rank}&6&13&8&14&3&2&13\\
 \text{coefficient}&-54&105&-51&-5&5&54&-54
 \end{array}
\]
Take the indicated linear combination of the predicted frequencies. The coefficients add to zero in each lower row and annihilate $1,T_j,T_j^2$ separately in each list. The result is zero. On the nominal entries the same combination is $-18879309$. The sum of the absolute coefficients is $328$, proving the last assertion. The program \texttt{ordered.py} implements both counts and tests this identity on each exception.
\end{proof}

This identity explains why the exact denominator can be larger than the factor $4$ in the range test. It remains to realize both endpoints.

\begin{proof}[Proof of Theorem \ref{ordered}]
For $\varepsilon<\rho_o$ we have $4\cdot980\varepsilon<190305$. For $\varepsilon<\rho_h$ we have $4\cdot980\varepsilon<H/82$. Thus Lemmas \ref{ordercount} and \ref{hcount} cover the $2$ problems. Apply Lemma \ref{diam} in each case.

For the converse use the following rank assignments. The $2$ pairs of columns give the $2$ competitors.
\begin{center}
\begin{tabular}{c cc cc}
\toprule
&\multicolumn{2}{c}{Increasing}&\multicolumn{2}{c}{$2$ constants}\\
$j$&$X$&$Y$&$X$&$Y$\\
\midrule
$0$&&$9$&&$8$\\
$1$&$6,10$&$5,11$&$6,10$&$5,11$\\
$2$&$5,7,13$&$2,7,13$&$4,7,13$&$2,7,13$\\
$3$&$1,8,14$&$1,10,15$&$1,8,14$&$1,10,15$\\
$4$&$2,9,15$&$3,12,17$&$2,9,15$&$3,12,17$\\
$5$&$3,11,16$&$4,14,18$&$3,11,16$&$4,14,18$\\
$6$&$4,12$&$6,16$&$5,12$&$6,16$\\
$7$&&$8$&&$9$\\
\bottomrule
\end{tabular}
\end{center}
For the first pair work in units of $1/3920$ MHz. Use the ground ladder
\[
 (0,5086608,13378926,23475150,35793520,49292830).
\]
In each column take the minimum of $4t_{ij}+\widetilde e_i$ over its rows and add $190305$. The resulting upper levels increase in each list. The ranges before adding the constant are
\[
 \begin{array}{c|rrrrrrrr}
 X&&229248&380610&357214&380610&260226&380610&\\
 Y&0&229248&380610&380610&236830&260226&260226&0 .
 \end{array}
\]
The error in the second ground spacing is $489474>380610$.

For the other pair work in units of $1/321440$ MHz and multiply the nominal integers by $328$. The ground ladder is
\[
 (0,425022400,1103620530,1930566258,2940953106,4050627120).
\]
The coefficients of $1,T_j,T_j^2$ are
\[
 \begin{array}{c|rrr}
 X&1549857729&173545814&-371940\\
 Y&1896144669&146025600&-118736 .
 \end{array}
\]
Substitution gives increasing upper levels and line errors at most $H$. The second spacing changes by $2H+1006304$. In both constructions successive ground spacings increase strictly.
\end{proof}

The examples settle the question for the spacing estimate alone as well. For the ground energies modulo translation we can go further. Claude suggested the next threshold and supplied the example at the endpoint. We prove the lower bound by keeping the sizes of the errors along a path in Lemma \ref{diam}.

\begin{thm}\label{qordered}
For the nominal lists with strictly increasing ground and upper ladders, the sharp open radius for $q(e,\widetilde e)\leq3\varepsilon$ alone is $54719/980$ MHz, or about $55.84$ MHz.
\end{thm}

\begin{proof}
Use units of $1/980$ MHz and put $R=54719$. Repeat the enumeration of Lemma \ref{ordercount} with $W=4R-1=218875$. The successive prefix counts are $3772,149804,920533,439102$, with $3134$ completions. For $i<j\leq i+2$ define signed costs
\[
 c_{ij}=\min C_{ij}-(e_j-e_i),\qquad
 c_{ji}=(e_j-e_i)-\max C_{ij}.
\]
Writing $h_i=\widetilde e_i-e_i$, Lemma \ref{strip} gives $h_j-h_i\leq c_{ij}+2\varepsilon$ in either direction. A positive cost on one step can now be canceled by a negative cost on another.

Set $c_{ii}=0$ and use $+\infty$ for missing edges. Starting from $D^{(1)}=c$, compute
\[
 D^{(m+1)}_{ij}=\min_k\big(D^{(m)}_{ik}+c_{kj}\big),\qquad m=1,2.
\]
For each of the $3134$ completions every entry of $D^{(3)}$ is at most $0$, as checked by \texttt{qordered.py}. Summing the inequalities on the resulting walks gives $h_j-h_i\leq6\varepsilon$ for every ordered pair. Taking half the oscillation proves the bound.

At $R$ take the increasing ground ladder
\[
 (0,868308,3315620,6394780,9778769,9868467)
\]
with the following ranks.
\[
 \begin{array}{c|cccccccc}
 j&0&1&2&3&4&5&6&7\\ \hline
 X&&7,9&6,8,14&1,10,15&2,11,16&3,12,13&4,5&\\
 Y&10&7,11&1,5,13&3,12,17&4,14,18&6,15,16&8,9&2
 \end{array}
\]
In each column take $\min_i(t_{ij}+\widetilde e_i)+R$ for the upper energy. Both upper ladders increase strictly and every line error is at most $R$. The oscillation of $h$ is $3350186>6R=328314$.
\end{proof}

For $2$-constant upper ladders the estimate on the whole ground ladder persists much longer. Here it is useful to reverse the order of the search. The strips of Lemma \ref{hcount} involve just one list at a time.

\begin{thm}
For the nominal lists with arbitrary increasing ground energies in the competing model and $2$-constant upper ladders, the sharp open radius for $q(e,\widetilde e)\leq3\varepsilon$ alone is
\[
 \frac{8375951879}{36117900}\ {\rm MHz}.
\]
It is approximately $231.906$ MHz. No monotonicity of either upper ladder is assumed.
\end{thm}

\begin{proof}
In units of $1/980$ MHz put $r=8375951879/36855$ and round up to $R=227268$. Write $t$ for the error in these units. We give the enumeration and the integer certificates for $t<r$.

Fill each list separately by rows $6,\ldots,1$, in decreasing column order within a row. Try every unused rank smaller than the rank just below it, with no restriction if that cell is absent. Test all available strips of Lemma \ref{hcount} at $R$ and reject any completed rectangle whose $2$ column differences differ by more than $4R$. The counts after each row are
\[
 \begin{array}{c|rrrrrr}
 i&6&5&4&3&2&1\\ \hline
 X&240&38640&232209&410204&93476&9063\\
 Y&4896&146889&1295420&3581046&2066731&53897 .
 \end{array}
\]
For each pair of completed lists put $w=\max_{ij}(\max C_{ij}-\min C_{ij})$. There are $14341179$ pairs with $w\leq4R$.

Write $h_i=\widetilde e_i-e_i$. For $i<j\leq i+2$ attach lengths $\min C_{ij}-(e_j-e_i)$ and $(e_j-e_i)-\max C_{ij}$ to the forward and backward steps. A path from $i$ to $j$ of $n$ steps with total length $V$ gives $h_j-h_i\leq V+2nt$. For $n\leq3$ it suffices to have $2V\leq(3-n)w$, since $w\leq4t$. Try every monotone path of at most $3$ steps in each direction for every pair of vertices. Exactly $97624$ assignments lack such a bound for some ordered pair.

For clarity we describe the remaining certificates. A certificate here is a linear combination of inequalities with positive integer weights. Take the 2 linear inequalities per line for errors at most $t$, followed by the 5 order inequalities $\widetilde e_i\leq\widetilde e_{i+1}$ and $t\leq R$. Use coefficients in the basis $1,T_j,T_j^2$ for the upper ladders. The file \texttt{qcerts.txt} gives $196$ lists of positive integer multipliers on selected inequalities. Adding the indicated multiples gives one of the following inequalities, with $d>0$ and $b$ the corresponding sum of right sides.
\[
 -dt\leq b,\qquad d(\widetilde e_j-\widetilde e_i-6t)\leq b .
\]
For $94172$ assignments a sum of the first type gives $-b\geq dr$, excluding them. For the other $3452$ assignments and each ordered pair of distinct indices there is a sum of the second type with $b\leq d(e_j-e_i)$. Thus $\max h_i-\min h_i\leq6t$ throughout. For reproducibility, order the cells by list, then by column $1,\ldots,6$, then by increasing lower index. Append the singletons in columns $0,7$ of $Y$. For each cell use the predicted frequency minus $t$ bounded above by the assigned value, followed by the negative predicted frequency minus $t$ bounded above by the negative assigned value. Number all $74$ inequalities from $0$. Each record starts with $i,j,d$ and the number of row and weight pairs that follow, with $i=j=0$ designating the first type of sum. The program \texttt{qlaw.cpp} checks all counts, both sides of each certificate and the following witness using integer arithmetic.

At $r$, multiply the integer lists by $884520$. Use these ranks and energies in the resulting units.
\[
\begin{array}{c|cccccccc}
 j &0&1&2&3&4&5&6&7\\ \hline
 X&&13,16&9,14,15&10,11,12&6,7,8&3,4,5&1,2&\\
 Y&15&13,17&7,14,16&8,11,12&2,5,6&1,3,4&9,10&18
\end{array}
\]
The lower energies in row order and the upper coefficients are
\[
 \begin{array}{c|rrr}
 \widetilde e&0&2145393138288&2674138357800\\
 &3073262993520&3496553488728&3572163745080\\ \hline
 X&1584536688849&781172152548&-19292858013\\
 Y&2486467734096&952607130124&-32380460188 .
 \end{array}
\]
The line errors are at most $201022845096=884520r$, while the end-to-end ground span changes by $7275589534920$, more than $6$ times this error.
\end{proof}

We can now compare the exact radii. For every row of the table the competing ground energies need only increase. Each number is the upper endpoint of the open interval of validity of the indicated estimate, in MHz, rounded to $3$ decimals.
\begin{center}
\begin{tabular}{lcc}
\toprule
Upper ladders & $\|\widetilde d-d\|_\infty\leq2\varepsilon$ & $q(e,\widetilde e)\leq3\varepsilon$\\
\midrule
Arbitrary & $38.856$ & $38.856$\\
Increasing & $48.547$ & $55.836$\\
$2$-constant, order free & $58.734$ & $231.906$\\
\bottomrule
\end{tabular}
\end{center}
The last jump concerns the distinction between local and accumulated errors. A change in one spacing exceeding $2\varepsilon$ need not produce a pair of ground levels whose separation changes by more than $6\varepsilon$. The proof keeps the signed errors along a path and allows cancellation. At the last endpoint the competing ground ladder contracts so much that even the separation of its extreme levels fails the test. The upper quadratics of this example need not increase. In particular we make no assertion of sharpness for the last entry with both restrictions imposed.

There is a useful general interpretation in terms of difference constraints. We use the shortest path method described by Cormen, Leiserson, Rivest and Stein \cite{CLRS}, keeping the strict inequalities for the level orders. In particular we can find the exact radius without any guess for the size or denominator of the endpoint when only order restrictions are present. This also explains why the much shorter path tests used above can give rigorous conclusions while discarding information.

Fix an assignment of each frequency $f$ to a cell. Use a variable $z_a$ at each vertex, absorbing the $2$ frequency offsets in the upper levels. An observed transition from $a$ to $b$ gives
\[
 z_b-z_a\leq f+t,\qquad z_a-z_b\leq -f+t.
\]
Represent these inequalities by arrows $a\to b$ and $b\to a$ labeled by their right sides. For every required order $z_a<z_b$ add an arrow $b\to a$ of length $0$, marked strict. Path lengths are now affine functions of the error allowance $t$. We assume the underlying graph of observed transitions is connected.

\begin{prop}\label{pathgeneral}
For a fixed assignment and real $C,k$, the set of $t\geq0$ for which there exists a competitor with
\[
 z_j-z_i>C+kt
\]
is an interval, possibly empty. Its finite endpoints are rational for rational data and rational $C,k$. Both the interval and the inclusion of its endpoints can be determined from simple cycles and simple paths.
\end{prop}

\begin{proof}
Require every simple cycle to have length at least $0$, with a strict inequality for any cycle containing a strict arrow. Also require each simple path from $i$ to $j$ to have length strictly greater than $C+kt$. These are necessary conditions by summation.

Conversely, fix $t$ satisfying the tests. Decrease each strict arrow length by the same small $\delta>0$. Since the tests are finite, choose $\delta$ small enough to preserve the cycle inequalities and the strict path bounds. There is no negative cycle. Put $z_a$ equal to the shortest distance from $i$ to $a$ in this modified graph. The triangle inequality on each arrow gives the desired linear constraints, including all the original strict orders. As $z_i=0$ and a shortest path to $j$ can be chosen simple, we obtain the claimed strict excess. All the tests on $t$ are affine inequalities in one variable, which proves the assertions about the interval.
\end{proof}

For the spacing bound take $C=e_j-e_i$ on consecutive ground indices in both directions, with $k=2$. For the estimate $q\leq3t$ take the same $C$ for every ordered ground pair, with $k=6$. Take the union of the failure intervals over these choices and all assignments. The infimum of this union is the sharp open radius, with the convention $\inf\emptyset=\infty$. At a specified error allowance one tests membership in the union itself. The direct computation grows rapidly. In the proof of Theorem \ref{qordered} we avoided most of it by producing short paths simultaneously for many assignments. The quadratic restriction on upper levels involves more than $2$ vertices at once and requires additional inequalities.

We return to the nominal promethium lists. How can we convert uncertainties on constants into errors on whole lists? For a single list write $\theta=(A_l,B_l,A_u,B_u)$, where $l$ and $u$ indicate lower and upper. Let $c_p$ be the row of $4$ coefficients of the frequency of line $p$ in Section 3.

\begin{prop}\label{boxes}
For a parameter change $z$ with $|z_i-h_i|\leq r_i$, the largest labeled error after optimal translation of the list is
\[
 R=\frac12\max_{p,q}\left(
 |(c_p-c_q)\cdot h|+\sum_i r_i|c_{pi}-c_{qi}|\right).
\]
This is also an upper bound after erasure of the labels. For the $4$ boxes below it is attained even with the labels erased.
\end{prop}

\begin{proof}
At fixed $z$ the best translation gives half the range of $c_p\cdot z$. Interchange the finite maximum with the maximum over the box and choose the signs for each pair. Sorting can only improve a matching.

Use the constants of Section 6 as origin. The center change $h$ has only a first coordinate. We take the quoted uncertainties of \cite{Studer} as half widths. In the first $2$ rows we use the combined lower $A$. In the last $2$ we use its separate fits.
\begin{center}
\begin{tabular}{lcrcr}
\toprule
Lower fit & nm & $h_1$ & $r$ in MHz & $R$ in MHz\\
\midrule
Combined & $452$ & $0$ & $(0.7,18,1.4,15)$ & $1977/70$\\
Combined & $468$ & $0$ & $(0.7,18,1.5,13)$ & $4549/140$\\
Separate & $452$ & $0.4$ & $(1.4,18,1.4,15)$ & $257/7$\\
Separate & $468$ & $-0.5$ & $(1.7,18,1.5,13)$ & $332/7$\\
\bottomrule
\end{tabular}
\end{center}
For the first $3$ rows take $z=h+(r_1,-r_2,-r_3,r_4)$. In the last row reverse all $4$ signs of the added vector. Sort the $2$ lists before and after the change separately and take half the range of their entrywise differences. This gives the last column in all $4$ cases, as checked with rational numbers in \texttt{boxes.py}.
\end{proof}

For the combined fit the larger error is $32.493$ MHz to $3$ decimals. There is room for a further line displacement strictly less than $1559/245$ MHz before reaching the radius of Theorem \ref{radius}. With separate fits the larger bound $47.429$ MHz exceeds that radius but stays below $\rho_o$ by $877/784$ MHz. These margins are relative to the fixed nominal lists. If one also allows a fitting residual it must be charged to the same budget by the triangle inequality.

We have used deterministic boxes. The $2$ fits share parameters and the quoted marginal errors do not specify a joint confidence region. In particular the last $2$ boxes allow different lower dipole constants. This leads to a question about the published numbers themselves.

\section{The Mainz experiment on 5 isotopes}

The $2$ transitions offer $2$ determinations of the same ground splittings. How closely do they agree if one works with the component frequencies? We follow the measurement from the ion source to the fitted constants and compare the $2$ determinations for each isotope from $^{143}{\rm Pm}$ to $^{147}{\rm Pm}$.

At the RISIKO mass separator in Mainz, Studer and collaborators \cite{Studer} sent a pulsed, injection-seeded probe beam across a beam of neutral atoms in the PI-LIST ion source. Further laser pulses ionized the excited atoms. Scanning the first excitation and counting ions of a selected mass gives a spectrum. The perpendicular geometry reduces Doppler broadening. The $2$ later pulses raise a separate problem. Applying them too early broadens the line, while applying them too late loses excited atoms. The measured lifetime of the upper level at $452$ nm was $19(2)$ ns. This lifetime and that of the radioactive nucleus enter quite different parts of the experiment.

Here are some operating figures reported by Studer and collaborators \cite{Studer}. The saturation powers refer to the indicated components of $^{147}{\rm Pm}$. They need not hold for the other components.
\begin{center}
\begin{tabular}{lcc}
\toprule
& $452$ nm & $468$ nm\\
\midrule
Transition used for saturation & $6\to5$ & $5\to6$\\
Power at half maximum ion yield & $8(2)$ mW & $0.6(2)$ mW\\
Probe power during spectroscopy & $5$ mW & $0.5$ mW\\
Ionization delay & $30$-$50$ ns & $30$-$50$ ns\\
Full width at half maximum & $100$-$170$ MHz & $150$-$250$ MHz\\
\bottomrule
\end{tabular}
\end{center}
For example, at $452$ nm the width went from about $250$ MHz to $150$ MHz with a loss of a factor of about $6$ in efficiency. Both power and delay changed in that comparison, from about $70$ mW and zero delay to $5$ mW and $30$ ns.

The group spent $3$ to $5$ seconds at each $10$ MHz step, with a rubidium reference check every $10$ steps. A scan took one to $2$ hours. All cases except $^{143}{\rm Pm}$ had at least $2$ data sets per transition. For each data set they fitted sums of Voigt profiles in SATLAS, fixing the nuclear spin. $2$ frequency readouts, from a wavelength meter and a scanning Fabry-Perot interferometer, and $3$ bin sizes gave $6$ analyses of the same observations. They used the spread of the results and combined different data sets by weighting. Treating these $6$ analyses as independent repetitions would overstate the information in a scan.

Radioactivity matters here on $2$ time scales. Consider a closed sample subject only to radioactive decay. A half-life $T$ multiplies the atom number after time $s$ by $2^{-s/T}$. In the table we use the central half-lives adopted in Table 1 of \cite{Studer} and a year of $365.25$ days. We compare a long optical scan with the interval between the $2$ composition measurements reported in the same paper.
\begin{center}
\begin{tabular}{crrr}
\toprule
Mass & Half-life & Loss in $2$ h (parts per million) & Loss in $19$ days\\
\midrule
$143$ & $265$ d & $217.95$ & $4.848\%$\\
$144$ & $363$ d & $159.11$ & $3.563\%$\\
$145$ & $17.7$ y & $8.93$ & $0.204\%$\\
$146$ & $5.53$ y & $28.60$ & $0.650\%$\\
$147$ & $2.6234$ y & $60.28$ & $1.365\%$\\
\bottomrule
\end{tabular}
\end{center}
The last column is relevant when comparing gamma spectroscopy with resonance ionization mass spectrometry. For instance the gamma estimates of atom numbers for masses $143,144,146$ were respectively $2.00,3.8,1.74$ in trillions. Restricting to these $3$, applying the decay factors and normalizing gives percentages
\[
 (26.08,50.23,23.69).
\]
The reported mass spectrometry percentages $17.2,35.2,18.7$ become $(24.19,49.51,26.30)$ on the same restricted set. This comparison assumes equal relative detection efficiencies. The authors report suppression of contaminants in LIST mode, including an interference at mass $146$. The gamma spectrum alone did not supply atom numbers for masses $145$ and $147$. The calculation in \texttt{decay.py} uses no imputation for either of them.

During a single scan the fractional loss from nuclear decay alone is below $2.2\cdot10^{-4}$ at these half-lives. Even multiplying by the sum $8$ of the angular weights in our $^{147}{\rm Pm}$ normalization gives less than $0.00176$ in absolute signal for kernels bounded by one. This estimate does not control depletion by release from the source, laser drift or changes of detection efficiency.

The dedicated $^{147}{\rm Pm}$ sample gave the best statistics. The group used its ratios $B_l/B_u$ to constrain the other isotopes and carried $B_l$ from the $452$ nm fit into the $468$ nm fit. They allowed the $2$ $A$ constants in each transition to vary and included extra error allowances of $1$ MHz for $A$ and $10$ MHz for $B$. This last distinction makes a direct comparison possible.

Here are the central values in MHz used below, from Tables 2 and 3 of \cite{Studer}. Superscripts $X,Y$ distinguish the $2$ transitions. The isotope shifts, included in \texttt{isotopes.py}, drop out of all the following distances.
\begin{center}
\begin{tabular}{cc r rr rr rr}
\toprule
Mass & $I$ & $B_l$ & $A_l^X$ & $A_l^Y$ &
$A_u^X$ & $B_u^X$ & $A_u^Y$ & $B_u^Y$\\
\midrule
$143$ & $5/2$ & $-47$ & $1368.9$ & $1363.9$ & $1104.0$ & $-14$ & $964.8$ & $-6$\\
$144$ & $5$ & $131$ & $329.0$ & $322.0$ & $265.2$ & $39$ & $227.6$ & $15$\\
$145$ & $5/2$ & $-135$ & $1255.7$ & $1254.8$ & $1011.7$ & $-40$ & $886.8$ & $-16$\\
$146$ & $3$ & $8$ & $429.8$ & $429.7$ & $347.1$ & $2$ & $302.6$ & $1$\\
$147$ & $7/2$ & $-407$ & $620.3$ & $619.4$ & $500.0$ & $-119$ & $438.2$ & $-48$\\
\bottomrule
\end{tabular}
\end{center}

Use the allowed lines from each of these $2$ separate fits, including the displayed rounded values of the dependent parameters. The ground labels run from $I-5/2$ to $m=I+5/2$ in unit steps. Number them from $1$ to $6$, using the same origin for the upper labels. Every list has the $4$ triples on consecutive ground indices and the double on indices $5,6$. At $I=5/2$ the line $0\to0$ is absent, leaving a singleton at the low end in $X$. The list $Y$ then starts with a triple and ends with a singleton. At $I=3$ only the left singleton of the usual $Y$ pattern is lost. For $I=5$ the pattern is the one of Section 6. The diagonal zero test of Section 6 gives no further loss in any case.

In particular the proof of Theorem \ref{word} extends to these patterns. Every internal pair of indices in a block also occurs in the other list. The edge count in Theorem \ref{block} becomes $3$ times the number of triples plus the actual number of doubles. When there is only one double its spacing is the final letter $a_*$, giving
\[
 N_a=\sum_b N_{ab}+1_{\{a=a_*\}}.
\]
With $2$ doubles the original proof applies. This explains why one can compare all $5$ isotopes even though their line counts differ.

\begin{defn}
The compatibility distance is the least maximum displacement of a line, over both lists, needed to obtain a common strictly increasing ground ladder. We allow separate offsets and free upper energies. In the labeled problem each line keeps its indices. In the unlabeled problem each list can be permuted independently.
\end{defn}

For example, the $2$ fits for $^{147}{\rm Pm}$ give lower dipole constants of $620.3$ and $619.4$ MHz. A difference of $0.9$ MHz looks small. Yet in the last triple the span from $F=4$ to $F=6$ differs by $9.9$ MHz between the $2$ lists. We have $4$ lines over which to distribute this discrepancy. Can we do this evenly while keeping all the other lines within the same tolerance?

Here and below we exhibit minimizers. Let $T(F)=F(F+1)/2$ for the actual angular momentum, which can be half-integral.

\begin{thm}\label{repair}
For the $5$ pairs of fitted lists the labeled distance is
\[
 r_{\rm lab}=\frac{2m-1}{4}|A_l^X-A_l^Y|.
\]
It is unchanged if all $3$ ladders must have the $2$-constant form. Erasing the labels gives the following distances with free upper energies, in MHz.
\[
 \begin{array}{c|cc|rr}
 \text{mass}&\#X&\#Y&r_{\rm lab}&r_{\rm unlab}\\ \hline
 143&15&15&11.25&11.25\\
 144&16&18&24.5&20.5625\\
 145&15&15&2.025&2.025\\
 146&16&17&0.25&0.25\\
 147&16&18&2.475&2.475
 \end{array}
\]
Only the second pair admits a strict improvement.
\end{thm}

\begin{proof}
In the last triple, subtract the lines from $m$ and $m-2$. The difference between the $2$ resulting spans is $(2m-1)|A_l^X-A_l^Y|$ in absolute value, since $B_l$ is common. Changing each of the $4$ lines by at most $r$ can remove at most $4r$ of this discrepancy.

For the converse take the mean of the lower dipole constants, keeping $B_l$. The lower ladder is increasing by substitution. For either list write $\delta$ for the change in its lower dipole constant. Up to offsets, add $\delta T(F)$ to the lower levels and $\delta P(G)$ to the upper levels, where
\[
 P(G)=(1-1/m)T(G)+m/2.
\]
These changes preserve the $2$-constant form. We claim that $|P(G)-T(F)|\leq m-1/2$ on the entire pattern. Indeed
\[
\begin{split}
 m-1/2-P(F+1)+T(F)&=\frac{(m-F-1)(m-F-2)}{2m},\\
 m-1/2+P(F-1)-T(F)&=\frac{(m-F)(3m+F-1)}{2m}.
\end{split}
\]
Both right hand sides are $\geq0$ since $m-F\in\{0,1,\ldots,5\}$ and $m\geq5$. Use monotonicity between the $2$ endpoints, with $P(-1)=P(0)$ when $F=0$. This attains the claimed labeled bound.

For the unlabeled lower bounds put $U$ units per MHz and use the proposed values $r$ from the last column. A strictly better result requires range cutoff $W=4Ur-1$. Apply the paired triple test of Lemma \ref{enum}. There is no need to test endpoints when no path reaches $4$ triples. The program \texttt{repair.py} gives
\[
 \begin{array}{c|rr|rrrr}
 \text{mass}&U&W&1&2&3&4\\ \hline
 143&1400&62999&37&7&2&0\\
 144&2100&172724&1152&12654&21955&3802\\
 145&140&1133&10&3&1&0\\
 146&700&699&3&2&1&0\\
 147&1960&19403&19&8&4&0 .
 \end{array}
\]
For mass $144$ the $3802$ paths give zero completions after the $2$ doubles in each list are imposed.

It remains to exhibit the improvement for mass $144$. In units of $1/8400$ MHz take the ground ladder
\[
 (0,9478462,21352954,36376662,54089980,75179860).
\]
Rank the separate fitted lists in descending order. Use the blocks
\[
 \begin{array}{c|cccc}
 j & 0 & 1 & 2 & 3\\ \hline
 X & &6,10&3,7,12&1,8,14\\
 Y &9&5,11&1,7,13&2,10,15\\[3pt]
 j&4&5&6&7\\ \hline
 X&2,9,15&4,11,16&5,13&\\
 Y&3,12,17&4,14,18&6,16&8 .
 \end{array}
\]
In each block add the proposed lower levels to their assigned frequencies in the same units. The range is at most $345450$. Taking the minimum plus $172725$ gives increasing upper levels in both lists and the required error $172725/8400$ MHz.
\end{proof}

How large is the disagreement in the measured constants themselves? Take the difference of the $2$ fitted ground dipole constants and divide its absolute value by the square root of the sum of the $2$ squared quoted errors. In order of increasing mass the results are
\[
 1.31,\qquad 1.22,\qquad 0.48,\qquad 0.02,\qquad 0.41 .
\]
For $^{144}{\rm Pm}$ the fits are $329.0(12)$ and $322.0(56)$ MHz. As Studer and collaborators \cite{Studer} point out, the deviations for masses $143,144$ have low statistical significance. These scales assume independent errors. The shared fit parameters and possible systematic effects limit the interpretation. In particular the value $24.5$ MHz measures the cost of reconciling the central component positions with equal weight on every line. It gives no evidence by itself of a conflict between the $2$ experiments.

\section{Quadrupole ratios in promethium-144}

For $^{144}{\rm Pm}$, erasing the labels in Theorem \ref{repair} lowers the distance from $24.5$ to $20.5625$ MHz. How much of this gain survives the hyperfine law? We first allow the constants of different electronic levels to vary independently. We then impose the quadrupole ratios used in the Mainz analysis.

\begin{prop}\label{fourchoices}
For the unlabeled $^{144}{\rm Pm}$ lists with $2$-constant upper ladders, the minimum error is
\[
 r_{\rm free}=\frac{19863655}{895856},\qquad
 r_{\rm law}=\frac{12883871}{561608}
\]
in MHz for an arbitrary increasing ground ladder and a $2$-constant increasing ground ladder, respectively. Both minima can be attained with increasing upper ladders.
\end{prop}

\begin{proof}
Put $z_j=8T(j+3/2)=(2j+3)(2j+5)$. Each constrained ladder is a quadratic in $z_j$, including its offset. Below $24.5$ MHz use the range cutoff $205799$ in units of $1/2100$ MHz. We get $1695,32950,108824,32885$ prefixes and $26$ completions, counting both assignments of the singletons. The strip test of Lemma \ref{hcount}, applied with $z_j$ at the closed error $24.5$ MHz, leaves exactly $4$ possibilities. Starting from the following columns in order of increasing upper index, independently exchange ranks $1,2$ in $X$ and ranks $9,10$ in $Y$ or leave either pair alone.
\[
\begin{array}{c|cccccccc}
X&&6,10&3,7,12&1,8,14&2,9,15&4,11,16&5,13&\\
Y&8&5,11&1,7,13&2,10,15&3,12,17&4,14,18&6,16&9
\end{array}
\]

Here are signed identities giving the lower bounds. Let $p$ be the rank at $X_{23}$, with the ground index first. For brevity $ij$ in a support denotes the cell of indices $i,j$ in the indicated list. Read the coefficients in the order of the supports.
\begin{center}
\small
\begin{tabular}{ccll}
\toprule
Ground & $p$ & Support & Coefficients\\
\midrule
Free & $1$ & $X:21,23,54,65,56$ & $16380,-39865,3510,37037,-17062$\\
&& $Y:32,23,34,65,56$ & $-18018,23485,18018,-37037,13552$\\
Free & $2$ & $X:21,34,65,56$ & $91,-550,693,-234$\\
&& $Y:21,34,65,56$ & $-91,550,-693,234$\\
Law & $1$ & $X:21,23,65,56$ & $10647,-25025,26026,-11648$\\
&& $Y:34,54,45,65$ & $18480,-18480,15048,-15048$\\
Law & $2$ & $X:21,34,65,56$ & $91,-550,693,-234$\\
&& $Y:34,54,45,65$ & $165,-165,594,-594$\\
\bottomrule
\end{tabular}
\end{center}
In each pair of rows the weights annihilate $1,z_j,z_j^2$ in each list. Across the $2$ lists they annihilate every ground row separately in the free case and $1,z_i,z_i^2$ in the constrained case. Thus the absolute weighted sum of the assigned data divided by the sum of absolute weights bounds the error from below. For $p=1$ the quotients are $r_{\rm free},r_{\rm law}$, and for $p=2$ they are $1287/56$ and $36036/1543$, respectively. The exchange in $Y$ affects no support.

For attainment use the displayed columns unchanged. For the free ground ladder take units of $1/120403046400$ MHz. Use the $6$ energies
\[
 \begin{array}{rrr}
 101423051376355&233848313528307&406746104615139\\
 620078889739507&875196860804835&1176659908880115
 \end{array}
\]
in row order. For the constrained ground ladder take units of $1/37740057600$ MHz. The following are the coefficients in the basis $1,z,z^2$ in the respective units, with the isotope shifts of Table 2 included in the data.
\[
 \begin{array}{cc|rrr}
 \text{ground}&\text{level}&1&z&z^2\\ \hline
 \text{free}&X&149913023741280&3836928000682&324775213\\
 &Y&0&3507753210730&-109380275\\
 \text{law}&l&0&1465564916242&232720593\\
 &X&67055332493520&1199848407898&116141977\\
 &Y&19927945073550&1097917125870&-24251025
 \end{array}
\]
Substitution gives increasing ladders and maximum absolute residuals $2669675232000$ and $865796131200$ respectively, giving the desired equalities. The script \texttt{law144.py} checks the enumeration, the signed identities and the witnesses.

\end{proof}

The $4$ thresholds for this isotope are thus $20.5625$, about $22.17$, about $22.94$ and $24.5$ MHz, as we constrain the upper levels, then the ground levels and finally the labels.

There is an important qualification. The experimentalists had a reason to tie the $B$ constants together. In the first-order interpretation each is proportional to the same nuclear quadrupole moment with an electronic factor depending on the level. Using the reference isotope to eliminate the electronic factors gives an additional restriction. It changes the answer.

\begin{thm}\label{transfer}
Keep the printed separate fits as input. For each isotope require the $3$ competing ladders to have the $2$-constant form, with
\[
 B_u^X=\frac{119}{407}B_l,\qquad
 B_u^Y=\frac{48}{407}B_l .
\]
Then the unlabeled and labeled minima agree for all $5$ isotopes and equal $r_{\rm lab}$ of Theorem \ref{repair}. For mass $144$ even the single constraint $B_u^X=tB_l$ with any $0\leq t\leq 1/3$ prevents an improvement below $24.5$ MHz.
\end{thm}

\begin{proof}
Only mass $144$ needs a new lower bound. On every one of the $4$ remaining assignments the following $7$ cells receive the same ranks. Set $a=(33t-22)/13$ and $b=-22/13-198t/91$.
\[
 \begin{array}{c|rrrrrrr}
 \text{cell}& X_{12}&X_{56}&X_{65}&Y_{34}&Y_{45}&Y_{54}&Y_{65}\\ \hline
 \text{rank}&3&5&16&3&4&17&18\\
 \text{coefficient}&1&11/5&-16/5&a&b&-a&-b
 \end{array}
\]
On substituting the level formula, the indicated sum of predicted lines equals $33(B_u^X-tB_l)/25$. On the assigned data the sum is $V=37523/100-4323t/25$. The absolute coefficients add up to $D=856/65-66t/91$. Thus a competitor satisfying the constraint must have error at least $V/D$ for any of the $4$ assignments. We have
\[
 V-\frac{49}2D>0\quad\text{for}\quad 0\leq t\leq1/3,
\]
as one sees at the endpoints. In fact $V/D$ there equals $487799/17120$ and $2890069/117640$. This rules out every strict improvement. The argument uses the $2$-constant law on the ground levels as well.

For attainment one must take care of rounding. For example $131\cdot 119/407$ differs from the displayed $39$. Keep the printed $B_l$ and average the $2$ lower dipole constants as before. Use the required upper quadrupole constants and change the fitted upper dipole constants by the following amounts in MHz.
\[
\begin{array}{c|rrrrr}
 \text{mass}&143&144&145&146&147\\ \hline
 \alpha_X&-1.95&-2.98&-0.36&-0.04&-0.37\\
 \alpha_Y&1.95&3.00&0.35&0.04&0.37
\end{array}
\]
In each list let $\alpha$ be this change, $\beta$ the change in upper $B$ and $\delta$ the change in lower $A$. Denote by $Q(G)$ the upper coefficient of $B$ in Section 3. Choose the offset so the $2$ extreme rows of the last triple have opposite residuals. The residual at $F,G$ is
\[
 \alpha(T(G)-T(m-1))+\beta(Q(G)-Q(m-1))
       +\delta\big(T(m)-m+1/2-T(F)\big).
\]
Substitution over $|F-G|\leq1$, $F+G\geq1$ in the $2$ allowed multiplets gives minimum $-r_{\rm lab}$ and maximum $r_{\rm lab}$ in all $10$ lists. The ladders increase. The script \texttt{transfer.py} checks these substitutions and the $7$ coefficients above.
\end{proof}

Thus one of the constraints used in the fit already has a consequence for the inverse problem without intensities. The calculation uses the ratios of the displayed reference constants. The exclusion holds throughout $[0,1/3]$, independently of rounding within this interval.

Claude observed that transferring only the $468$ nm ratio still allows an improvement and supplied an example near $23.67$ MHz. We can compute the exact gain. In fact we can let both ratios vary and determine the whole region where an improvement is possible.

Write $x=B_u^X/B_l$ and $y=B_u^Y/B_l$. Keep the input lists for $^{144}{\rm Pm}$ and use the $2$-constant law on all $3$ ladders, with the lower levels increasing. Call a pair $(x,y)$ admissible if we can match the $2$ lists with error strictly less than $24.5$ MHz.

\begin{thm}\label{regions}
The admissible region for $^{144}{\rm Pm}$ is the union of the interiors of $2$ convex polygons with $21$ and $18$ vertices. Their vertices are specified in the proof. In particular a prescribed $452$ nm ratio alone allows a strict improvement exactly when
\[
 \frac{68359}{201696}<x<\frac{25951}{38272}.
\]
With only the $468$ nm ratio $y=48/407$ prescribed, the exact minimum is
\[
 \frac{14605336746}{617000663}=23.67150899\ldots
\]
in MHz. All these conclusions hold also with increasing upper ladders.
\end{thm}

\begin{proof}
Use the $4$ assignments in Proposition \ref{fourchoices}. Let $p$ be the rank at $X_{23}$ and $q'$ the rank at $Y_{33}$. Thus $p=1,2$ and $q'=9,10$. Order the $34$ cells lexicographically by list, lower index and upper index, putting $X$ first. Write $f$ for the assigned frequencies in MHz and $M$ for the matrix of the level differences in Section 3 in the following variables, including the $2$ offsets,
\[
 w=(c_X,c_Y,A_l,B_l,A_u^X,B_u^X,A_u^Y,B_u^Y).
\]
Use the exact formula with $K_F$ in that section. Write $N$ for $M$ stacked above $-M$ and $b$ for $f$ stacked above $-f$. The closed error test is
\[
 Nw\le b+r{\bf 1},\qquad r=49/2 .
\]
We first work without order constraints. In the computations below we number these $68$ rows from $0$. Only $19$ of them are needed in the certificates. In alphabetical order the letters A through S stand for the following row numbers
\[
 2,5,14,18,21,24,27,33,35,38,41,47,53,56,57,59,62,65,67 .
\]

Here is the arithmetic rule for reading the certificates. In a system $Lz\le d$ a string $S$ selects rows. For an upper bound on $g^tz$ solve $L_S^t\lambda=g$ and check $\lambda_i\geq0$. The bound is $\lambda^td_S$. For attainment solve $L_Sz=d_S$ when square and check all the inequalities. All systems used for the multipliers are consistent with unique solution. For a lower bound change the sign of the objective.

First take $L=(N,-{\bf 1})$, $d=b$ and minimize the last coordinate, the allowed error. For $q'=9$ the strings \texttt{BCEIJLO} and \texttt{ABCEILO} for $p=1,2$ give the lower bounds
\[
 55146431/1946680,\qquad 6157559/217400 ,
\]
both above $28$ MHz. For $q'=10$ take $L=N$, $d=b+r{\bf 1}$. The strings \texttt{ACEJLP} and \texttt{ACEKLP} give lower bounds $2833081/27456$ and $1996697/18447$ on $B_l$. In particular $B_l>100$ throughout, which justifies taking ratios.

Next impose $B_u^Y=(48/407)B_l$ by substitution, removing the last column of $N$ after adding $48/407$ times it to column $4$, with columns counted from $1$. Append $-{\bf 1}$ as in the error minimization. Both the bound and the attaining solution are obtained as follows.
\begin{center}
\begin{tabular}{cclc}
\toprule
$p$ & Rows & Minimum in MHz & Approximation\\
\midrule
$1$ & \texttt{ACEFHJLR} & $217034023349/9153927740$ & $23.70939$\\
$2$ & \texttt{ACFGHKLR} & $14605336746/617000663$ & $23.67151$\\
\bottomrule
\end{tabular}
\end{center}
Both solutions have strictly increasing ladders. In particular each assignment has a point satisfying all the original error inequalities strictly at $r=49/2$.

For the polygons return to $L=N$, $d=b+r{\bf 1}$ without any ratio constraint. For $p=1$ use the following strings in row order.
\begin{center}
\small\ttfamily
\begin{tabular}{lllllll}
CFGILPQR&CFGILNPR&CFGILMNR&CFIJLMNR&CFJLMNRS&CEFJLNRS&ACEFJLNS\\
ACEJLNPS&ACEJNPRS&ACEFJNPR&ACEFJPQR&ACEFHJPQ&ACEFHJQR&ACDEHJQR\\
ACDHJLQR&ACDHIJLR&ABCDHILR&BCDEHILR&BCEFHILR&BCFGHILR&CFGHILQR
\end{tabular}
\end{center}
For $p=2$ the corresponding list is
\begin{center}
\small\ttfamily
\begin{tabular}{llllll}
CFGHILQR&CFGILPQR&CFGILNPR&CFGILMNR&CFIKLMNR&ACFKLMNR\\
ACFKLNPR&ACFGKNPR&ACFGKPQR&ACFGHKQR&ACEFHKQR&ACEFHIKR\\
ACDEHIKR&ACDHIKLR&ABCDHILR&BCDEHILR&BCEFHILR&BCFGHILR
\end{tabular}
\end{center}
Each string gives a solution $w$ of the indicated $8$ equalities. Substitution verifies all $68$ inequalities and strict increase in each ladder. Project to $(x,y)$. For consecutive projected points $(x,y),(x',y')$, including the last and first, put
\[
 a=y'-y,\qquad d'=x-x',\qquad h=ax+d'y.
\]
Every other listed point is strictly on the side $aX+d'Y<h$. Using the first string of the pair, solve for the multipliers as above with objective
\[
 a B_u^X+d' B_u^Y-h B_l.
\]
In each case the multipliers are positive or zero, at least one is positive, and the bound is exactly $0$. This verifies every supporting line. Strict error inequalities give strict inequalities on all these lines. These rational operations are implemented in \texttt{polygons.py}.

Conversely, projection by a common positive denominator takes a segment onto the whole segment joining the projected endpoints. Indeed one can lift a convex combination by dividing the weights by the respective denominators and normalizing again. Thus every point of the closed polygon lifts to a feasible point for the closed error test. To lift an interior point with strict inequalities, join it to the projection of the strict solution found above and extend the segment to the boundary. Giving the strict solution positive weight proves the assertion. This construction preserves all the strict orders.

Taking the extreme first coordinates gives the same left endpoint $68359/201696$ for both polygons, with right endpoints $25951/38272$ and $2077/3438$ respectively. This proves the claimed interval.
\end{proof}

At the minimum with only the $468$ nm ratio prescribed, the second assignment has $A_l=325.44315$ and $B_l=129.39550$ MHz to $5$ decimals. It requires $B_u^X=56.65707$ MHz to the same precision, hence $x\simeq0.438$. Thus the freedom left in the other transition is substantial.

The figure shows both polygons. The vertical line at the reference value $119/407$ misses both of them. The horizontal line at $48/407$ cuts both. The black point gives the reference ratios, and the colored point gives the minimizing example with only the $468$ nm ratio prescribed.
\begin{center}
\begin{tikzpicture}[x=20cm,y=5.8cm]
\foreach \x in {0.3,0.4,0.5,0.6,0.7}{
 \draw[black!14] (\x,-.69)--(\x,.255);
 \node[font=\small,below] at (\x,-.69) {$\x$};}
\foreach \y in {-0.6,-0.4,-0.2,0,0.2}{
 \draw[black!14] (.26,\y)--(.715,\y);
 \node[font=\small,left] at (.26,\y) {$\y$};}
\draw[black!65] (.26,.255)--(.26,-.69)--(.715,-.69);
\draw[sea,fill=sea,fill opacity=.15,thick] plot coordinates {(0.33892095,-0.24408020) (0.34028025,-0.26919659) (0.34407107,-0.29046048) (0.38045631,-0.39433026) (0.47640994,-0.58289974) (0.48863387,-0.59420519) (0.62100313,-0.65198599) (0.63930011,-0.63265989) (0.66764935,-0.59343009) (0.67297587,-0.56828617) (0.67806752,-0.49077052) (0.67806752,-0.12834448) (0.65152544,-0.01402721) (0.63891652,0.00830895) (0.52797824,0.12778095) (0.41120931,0.21022395) (0.39127062,0.20497140) (0.39087921,0.20470536) (0.38666377,0.20016194) (0.38540889,0.19723465) (0.33892095,-0.02470550)}--cycle;
\draw[rust,fill=rust,fill opacity=.12,thick] plot coordinates {(0.33892095,-0.02470550) (0.33892095,-0.24408020) (0.34028025,-0.26919659) (0.34407107,-0.29046048) (0.39736863,-0.44261024) (0.51750090,-0.56210905) (0.52780257,-0.55049664) (0.60024226,-0.26919659) (0.60413031,-0.24408020) (0.60413031,-0.02470550) (0.60003522,-0.01402721) (0.49254346,0.16279302) (0.48398394,0.17242248) (0.43079432,0.21538333) (0.39127062,0.20497140) (0.39087921,0.20470536) (0.38666377,0.20016194) (0.38540889,0.19723465)}--cycle;
\draw[densely dashed] (.292383,-.69)--(.292383,.255);
\draw[densely dashed] (.26,.117936)--(.715,.117936);
\fill (.292383,.117936) circle(2pt);
\fill[rust] (.43785965,.117936) circle(2.4pt);
\node[font=\scriptsize,anchor=north west] at (.439,.111) {$468$ nm only};
\node[anchor=south,font=\small] at (.292383,.26) {$119/407$};
\node[anchor=west,font=\small] at (.715,.117936) {$48/407$};
\node[font=\small] at (.488,-.82) {$x$ at $452$ nm};
\node[rotate=90,font=\small] at (.205,-.215) {$y$ at $468$ nm};
\node[sea] at (.626,-.41) {$p=1$};
\node[rust] at (.47,-.235) {$p=2$};
\end{tikzpicture}
\end{center}
The left edge has a short independent explanation. In the $7$-line calculation of Theorem \ref{transfer} the signs of $a,b$ remain unchanged up to $x=68359/201696$. At this value $V=(49/2)D$ exactly. The polygon calculation proves that the exclusion cannot be extended to the right.

\section{Line separations in the Mainz spectra}

How closely do the fitted constants reproduce the features visible in the published spectra? Studer and collaborators \cite{Studer} direct requests for the scans to the corresponding author. We can already make a limited check by measuring horizontal separations in their Figure 5. This removes the isotope shift and the choice of frequency origin. We use $2$ kinds of differences, one canceling an upper level and one sensitive to the ratio of the $2$ dipole constants.

In the $452$ nm panels we select the features near the predicted positions for $m\to m-1$ and $m-1\to m-1$. Their separation as individual transitions is the last ground spacing. Below are the horizontal coordinates in pixels, the separation read from the plot and the value computed with the separate $452$ nm fit, in MHz.
\begin{center}
\begin{tabular}{crrrr}
\toprule
Mass & Left feature & Right feature & Plot & Table 2 prediction\\
\midrule
$143$ & $205$ & $411$ & $6816$ & $6816.3$\\
$144$ & $331.5$ & $408$ & $2531$ & $2526.5$\\
$145$ & $211$ & $398$ & $6187$ & $6197.5$\\
$146$ & $329.5$ & $400.5$ & $2349$ & $2368.3$\\
$147$ & $279$ & $386$ & $3540$ & $3512.5$\\
\bottomrule
\end{tabular}
\end{center}
All differences at this setting are within a horizontal pixel. These features were selected using the model. In particular we do not infer the assignments from their heights. A blend can move a maximum appreciably.

The $468$ nm panels allow a more discriminating comparison. In the text Studer and collaborators \cite{Studer} give $A_l^Y/A_u^Y=1.455(10)$. The same number appears in the article reproduced in \cite{Thesis}. The $5$ quotients from Table 2, in order of increasing mass, are
\[
 1.41366,\quad 1.41476,\quad 1.41498,\quad 1.42003,\quad 1.41351 .
\]
For a numerical check, write $R=A_l^Y/A_u^Y$ and let $s_l,s_u$ be the quoted errors. Under an independence approximation, first order propagation gives $s_R^2=(s_l^2+R^2s_u^2)/(A_u^Y)^2$. Weighting by $1/s_R^2$ gives $1.4146(21)$, as checked in \texttt{fitcheck.py}. The difference from $1.455(10)$ is about $3.95$ times the $2$ errors combined in quadrature. This is a scale comparison only. The printed summary and the individual fits concern the same data, and the covariances needed for a significance test are unavailable.

Which description better predicts the plotted separations? For $^{143}{\rm Pm}$ and $^{145}{\rm Pm}$ consider the $4$ features corresponding to $F\to F$ with $F=5,4,3,2$. By Section 3 the span is
\[
 \nu_{22}-\nu_{55}=12(A_l^Y-A_u^Y)+\frac9{50}B_l
                    +\frac{18}{35}B_u^Y.
\]
We compare the table with the result of changing only $A_u^Y$ to $A_l^Y/1.455$. The last $3$ columns are in MHz.
\begin{center}
\begin{tabular}{ccrrr}
\toprule
Mass & Feature positions in pixels & Plot & Table 2 & Ratio $1.455$\\
\midrule
$143$ & $789,853,903,940.5$ & $4769$ & $4778$ & $5107$\\
$145$ & $813,869,917,953$ & $4407$ & $4383$ & $4676$\\
\bottomrule
\end{tabular}
\end{center}

To indicate the size of the discrepancy, move either end by up to $2$ pixels and change the scale by up to $0.10$ pixel per GHz. The resulting intervals are about $[4628,4911]$ and $[4267,4547]$ MHz. The following plot compares these intervals with the $2$ predictions.
\begin{center}
\begin{tikzpicture}[x=1.06cm,y=.73cm]
\foreach \x in {0,2,4,6,8,10}{
 \draw[black!14] (\x,0.2)--(\x,2.4);
 \pgfmathtruncatemacro{\tick}{4200+100*\x}
 \node[below,font=\small] at (\x,.25) {\tick};
}
\draw[black!50] (0,.25)--(10,.25);
\node[anchor=west,font=\small] at (10.55,.14) {MHz};
\foreach \y/\mass/\lo/\hi/\read/\tablex/\ratiox in
 {2/143/4.28/7.11/5.69/5.78/9.07,1/145/.67/3.47/2.07/1.83/4.76}{
 \node[anchor=east] at (-.22,\y) {$^{\mass}{\rm Pm}$};
 \draw[black!25,line width=5pt] (\lo,\y)--(\hi,\y);
 \draw[very thick] (\read,\y-.17)--(\read,\y+.17);
 \fill[sea] (\tablex,\y) circle (3.4pt);
 \draw[rust,thick] (\ratiox-.08,\y-.12)--(\ratiox+.08,\y+.12)
   (\ratiox-.08,\y+.12)--(\ratiox+.08,\y-.12);
}
\node[font=\small] at (1.3,2.92) {Readout and range};
\draw[black!25,line width=5pt] (-.93,2.92)--(-.32,2.92);
\draw[very thick] (-.62,2.75)--(-.62,3.09);
\fill[sea] (3.65,2.92) circle (3.4pt);
\node[anchor=west,font=\small] at (3.84,2.92) {Table 2};
\draw[rust,thick] (6.32,2.8)--(6.48,3.04) (6.32,3.04)--(6.48,2.8);
\node[anchor=west,font=\small] at (6.57,2.92) {Ratio $1.455$};
\end{tikzpicture}
\end{center}
The $2$ table predictions fall inside their respective ranges. The modified predictions lie outside. The ranges describe sensitivity to the readout choices. They are not statistical intervals. This check favors the table for the calculation here. It cannot establish the origin of the discrepancy.

For reproducibility, the pixel coordinates refer to a $1191$ by $1582$ rendering of page 7 with origin at the upper left. Grid lines at $-6,6$ GHz on the left are near $217.65,580.34$, and those at $-10,2$ GHz on the right near $672.49,1053.72$. We use scales $30.225,31.77$ pixels per GHz. In each selected window we take the highest pixel with all $3$ color channels below $110$ on the $0$ to $255$ scale, averaging the horizontal coordinates in a tie. A pixel may belong to a point, an error bar or the plotted fit. Changing the threshold to $80$ or $140$ changes the $2$ right-hand spans by at most $48$ MHz. On the left the $^{144}{\rm Pm}$ value moves by about $99$ MHz at the darker threshold.

The windows and derived upper contours are supplied in \texttt{figure5.py} and \texttt{figure5.csv}. They are measurements on a rendering of Figure 5 of Studer and collaborators \cite{Studer}, adapted under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. They contain no original scan records. In particular, they cannot resolve the small differences between the compatibility distances for mass $144$.

\section{Recovery from synthetic Voigt profiles}

The closest nominal lines in $X,Y$ are separated by just $4.2$ and $12.25$ MHz respectively, compared with the Mainz linewidths of $100$ to $250$ MHz in Section 9. Several lines can appear as a single maximum. A linewidth and an error bar on a fitted center have different meanings.

First consider an ideal continuous measurement with a common normalized Voigt profile, allowing the Gaussian and Cauchy limits.

\begin{prop}
Suppose an exact profile on the real line has Fourier transform
\[
 \widehat f(t)=e^{-a t^2-b|t|}\sum_{k=1}^N c_k e^{itx_k}
\]
with distinct real $x_k$ and positive $c_k$. Then $a,b$ and all positions and weights are determined up to a permutation of the terms.
\end{prop}

\begin{proof}
For a finite exponential sum $P$ with distinct frequencies one has
\[
 \lim_{T\to\infty}\frac1T\int_0^T |P(t)|^2\,dt=\sum_k |c_k|^2
\]
by integrating the cross terms. Compare $2$ descriptions. If their pairs $(a,b)$ differ, take the lexicographically smaller one and divide out its exponential. Its trigonometric sum tends to zero at infinity because the other sum is bounded and the remaining exponential decays. This contradicts the mean square formula. With equal pairs, apply that formula to the difference after collecting equal frequencies.
\end{proof}

This exact observation gives no uniform precision on a finite noisy scan. For example, for a twice differentiable profile $V$ with bounded second derivative one has
\[
 \left\|\frac{V(\,\cdot-h)+V(\,\cdot+h)}2-V\right\|_\infty
 \leq\frac{h^2}2\|V''\|_\infty .
\]
Thus a pair of components separated by $2h$ can approach a single profile to second order. One can also keep the intensities throughout the calculation and use common energy differences to restrict overlapping lines.

We give a local test on $2$ continuous families of Voigt profiles. The following data are synthetic. Each competing center is the difference of an upper and a lower level, with a common lower ladder for the $2$ lists. Offsets can be absorbed in the upper levels. There is no unknown background or extra gain in the test. With frequencies in MHz put
\[
 V_{\sigma,\gamma}(d)=\int_{\mathbb R}e^{-x^2/(2\sigma^2)}
 \frac{\gamma}{\pi(\gamma^2+(d-x)^2)}\,dx .
\]
Our intensity convention uses a Gaussian of unit height and a Cauchy density of unit area. The nominal signal is the sum of translates with coefficients $s_{FG}$ from Section 6. Use the Section 3 formula without additive constants for the centers $x_{FG}=u_G-e_F$ or $v_G-e_F$. Take $(\sigma,\gamma)=(60,5)$ and $(80,10)$ for the $2$ lists. The individual kernels have full widths at half maximum in $(146,148)$ and $(198,200)$ MHz. We sample each signal at $-6500,-6490,\ldots,3500$.

\begin{prop}\label{basevoigt}
Suppose every sampled ordinate of a second model differs from its nominal value by at most $0.020$. Allow the common widths in each list to vary independently within $5\%$ for $\sigma$ and $20\%$ for $\gamma$. Let every coefficient lie between $0.9s_{FG}$ and $1.1s_{FG}$, except that the lower limit is zero for $2\to2$ at $452$ nm. If each indexed center is within $200$ MHz of its nominal value, then
\[
 |\widetilde d_i-d_i|\leq b_i,\qquad b=(90,79,46,42,29)
\]
in MHz. Under the same assumptions, a $2$-constant ground Hamiltonian satisfies $|\widetilde A-A|<8$ and $|\widetilde B-B|<85$ in the same units.
\end{prop}

\begin{proof}
Use one vertex for each of the $6+6+8$ levels. Write $h_i$ for the shift of level $i$ and $R_{ij}$ for an upper bound on $h_j-h_i$. A prior center window gives $2$ arrows of length $200$. Take shortest paths. At a sample position $t$, enclose each term by $[m_p,M_p]$ using its present center window, coefficient range and kernel bounds. If the sample interval is $[l,r]$, the contribution of term $p$ must lie in
\[
 \left[l-\sum_{q\ne p}M_q,\ r-\sum_{q\ne p}m_q\right].
\]
Denote these endpoints by $L,H$. For integer distances $k$ use decreasing bounds $a_k,b_k$ on the contribution, including the coefficient range. The kernel decreases with distance since each factor is symmetric decreasing. This follows, for example, by writing the factors as superpositions of indicators of centered intervals. Thus $|t-x_p|$ is at most $1+\max\{k:b_k\geq L\}$ and at least $\min\{k:a_k\leq H\}-1$. These tests can use $0\leq k\leq13000$, beyond all possible distances. Intersect the outer intervals for each line, then trim each endpoint by all open inner exclusions containing it. The new windows again give $2$ directed bounds per line. Repeat this simultaneous update followed by shortest paths $10$ times.

We detail the rounding in \texttt{voigt.py}. The kernel is increasing in $\sigma$. Its second derivatives with respect to distance and to $\gamma$ have absolute value at most $1/\sigma^2$, by integration of the Fourier representation with factor $e^{-\sigma^2 t^2/2-\gamma |t|}$. Hence linear interpolation in either variable over a step $s$ costs at most $s^2/(8\sigma^2)$. We use this for nominal samples on the integer distance grid and for enclosing a range of $\gamma$ using its endpoints. Candidate distance ranges are rounded outward to integers.

For integer $d$, the unit trapezoidal sum for $V$ has error at most
\[
 \frac{2\exp(\gamma^2/(2\sigma^2))}{\exp(2\pi\gamma)-1}<10^{-9}
\]
in these ranges. Indeed, the Fourier transform of the integrand at $\xi>0$ is bounded in modulus by the average of $e^{-\gamma|\xi-Z|}$ for a centered normal $Z$ of variance $1/\sigma^2$. Use $e^{-\gamma\xi}E(e^{\gamma Z})$ and sum the nonzero frequencies $2\pi k$ by Poisson summation. Truncation to $|m|\leq900$ costs less than $10^{-20}$ by the Gaussian tail.

Take $P=10^8$. Round each factor and the final convolution down to multiples of $1/P$. Use $355/113$ for $\pi$. For the Gaussian use $(1-x/2^{50})^{2^{50}}$ with $x=m^2/(2\sigma^2)\leq125$, rounding down to $40$ decimal places at initialization and each squaring. The approximation error before the final floor is at most $x^2/(2^{50}-x)+2^{51}10^{-40}$. Thus Gaussian errors are below $2/P$ and Cauchy errors below $1/P$ plus $10^{-7}$ times the Cauchy value. By integral comparison the sums of integer translates of the $2$ factors are bounded by $1+84\sqrt{2\pi}<213$ and $1+1/(4\pi)<2$. In units of $1/P$ the $2$ factor errors, the floor and the quadrature error together cost less than $4+213+20+1+1<300$.

The $5$ pairs of directed bounds in units of $1/1960$ MHz are
\[
 \begin{array}{c|rrrrr}
 i&1&2&3&4&5\\ \hline
 R_{i,i+1}&103712&153818&88928&76510&54712\\
 R_{i+1,i}&174608&126462&85512&82250&55048 .
 \end{array}
\]
We also find $R_{31}=1753/28$ and $R_{35}=5517/140$ in MHz. With $a=\widetilde A-A$, $b=\widetilde B-B$, these give
\[
 -5a+17b/28\leq1753/28,\qquad 9a-27b/140\leq5517/140.
\]
The last gap gives $-983/35\leq6a+18b/35\leq977/35$. Elimination yields $-1379/174\leq a\leq133/30$ and $-761/9\leq b\leq7213/87$.
\end{proof}

Here are some variations of the same experiment. Let $D$ be the initial center radius in MHz, $\eta$ the absolute error per ordinate and $w$ the relative tolerance on each angular weight. The weakest $452$ nm line can disappear throughout the table. The other assumptions are unchanged. We round the $5$ certified bounds upward to whole MHz.
\begin{center}
\begin{tabular}{rrcrrrrr}
\toprule
$D$ & $\eta$ & $w$ & $d_1$ & $d_2$ & $d_3$ & $d_4$ & $d_5$\\
\midrule
$100$ & $0.020$ & $10\%$ & $90$ & $79$ & $46$ & $42$ & $29$\\
$200$ & $0.010$ & $10\%$ & $79$ & $69$ & $40$ & $36$ & $25$\\
$200$ & $0.020$ & $10\%$ & $90$ & $79$ & $46$ & $42$ & $29$\\
$200$ & $0.050$ & $10\%$ & $123$ & $111$ & $71$ & $65$ & $42$\\
$200$ & $0.020$ & $25\%$ & $107$ & $104$ & $70$ & $64$ & $42$\\
$200$ & $0.020$ & $50\%$ & $134$ & $219$ & $91$ & $107$ & $58$\\
$500$ & $0.020$ & $10\%$ & $90$ & $82$ & $47$ & $42$ & $29$\\
$1000$ & $0.020$ & $10\%$ & $91$ & $116$ & $61$ & $48$ & $29$\\
$2000$ & $0.020$ & $10\%$ & $92$ & $144$ & $62$ & $49$ & $30$\\
\bottomrule
\end{tabular}
\end{center}
The third row improves on the $400$ MHz allowed by the initial windows. Restoring the usual lower bound on the weakest coefficient gives the same $5$ rounded bounds. Its nominal contribution is at most $1/252$. Widening the other weight ranges has a larger effect, especially on the second gap. We next examine the sharpness of the bounds in this row.

How much room is there inside these bounds? Claude suggested looking for actual perturbations by successive linear programs. We used the derivatives of the Voigt function for this search, allowing infeasible intermediate steps. Only the final rational models enter the proof.

\begin{prop}
Under the assumptions of Proposition \ref{basevoigt} the supremum of the absolute error in each of the $5$ gaps is at least the corresponding entry of
\[
 (36.53,31.78,14.06,11.92,8.51)
\]
in MHz. The examples for the individual gaps can be different.
\end{prop}

\begin{proof}
Each row of \texttt{profile\_witnesses.txt} gives $20$ level shifts, $4$ widths and $34$ weight multipliers in units of $10^{-7}$, with levels in label order and multipliers in decreasing nominal frequency order within each list. The code \texttt{inside.py} checks the windows and evaluates both scans on the $1001$ sample points each. In order of the targeted gap the signed changes, in units of $10^{-7}$ MHz, are
\[
 (-365335169,317897297,-140692998,119220726,-85178889).
\]
The largest certified ordinate error over all examples is at most $0.019970$.

Here are details on precision. Apply the same quadrature with $P=10^9$ for both the nominal and perturbed signals. The integer grid error in units of $1/P$ is below $4+213+200+1+1<500$ by the preceding estimates. Interpolate cubically at distance $d$ using the integers $[d]-1,\ldots,[d]+2$. The sum of the absolute interpolation weights is $1+r(1-r)\leq5/4$ with $r=d-[d]$. The fourth derivative has absolute value at most $3/\sigma^4$ by the Fourier formula. The product of the $4$ distances to the nodes is at most $1$, so interpolation costs at most $3/(24\sigma^4)$. Including a final rounding down, $700/P$ covers each kernel value. Multiply each bound by the corresponding weight and add the error budgets of both signals.
\end{proof}

We can also improve the upper bounds by requiring a single amplitude for each line across the entire scan.

\begin{prop}
Under the assumptions of Proposition \ref{basevoigt} the $5$ upper bounds in MHz can be reduced to
\[
 (56.09,53.48,22.63,18.04,12.09).
\]
For a $2$-constant ground Hamiltonian we obtain $|\widetilde A-A|<3.47$ and $|\widetilde B-B|<50$ MHz.
\end{prop}

\begin{proof}
Subdivide both width intervals into unit intervals in MHz. Keep a separate copy of the preceding final matrix for each of the $12$ width boxes of $X$ and the $32$ of $Y$. Start each copy with the original weight ranges. Apply the same kernel bounds on each box.

For each line cover its current center interval $[u,v]$ by $[j,j+1]$ for integers $[u]\le j\le [v]$. At a sample $t$ in the range of $300$ MHz on either side of the nominal center, put $k=\max(t-j-1,j-t)$. The distance lies in $[k,k+1]$. If $A,B$ are the kernel bounds from the lower envelope at $k+1$ and the upper envelope at $k$, the weight must belong to
\[
 [L/B,H/A]
\]
with the preceding residual bounds $L,H$. Here $A>0$ in every test. Round these endpoints outward to units of $1/1260000$ for $X$ and $1/33600$ for $Y$. Intersect over the samples and with the current weight range. Discard center intervals with empty intersection and retain the hulls of the surviving centers and weights separately.

Process the $X$ boxes and then the $Y$ boxes, repeating this pair of steps $5$ times. For each box first intersect its matrix with the current global matrix by entrywise minimum and take shortest paths. Update all its lines simultaneously and take shortest paths again. After each list intersect the global matrix with the entrywise maximum of the matrices of that list and take shortest paths. The maximum is valid because the width boxes cover every competitor.

The resulting entries in units of $1/1960$ MHz in \texttt{outer.py} are
\[
\begin{array}{c|rrrrr}
 i&1&2&3&4&5\\ \hline
 R_{i,i+1}&68432&104818&41888&35350&21392\\
 R_{i+1,i}&109928&89222&44352&31290&23688 .
\end{array}
\]
Also $(R_{53},R_{35},R_{36},R_{31})=(75642,55678,75110,83510)$ in the same units. Eliminate the quadrupole change using the pairs $(R_{43},R_{54})$ and $(R_{35},R_{36})$ to obtain $-52/15\le\widetilde A-A\le257/90$ in MHz. Eliminating the dipole change with $(R_{35},R_{65})$ and $(R_{31},R_{56})$ gives $-1303/27\le\widetilde B-B\le4343/87$.
\end{proof}

To summarize, let $E_i$ be the supremum of the absolute error of spacing $i$ with the windows, width ranges and tolerance of Proposition \ref{basevoigt}. Each column gives an interval for a different extremal problem, in MHz.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
 & $E_1$ & $E_2$ & $E_3$ & $E_4$ & $E_5$\\
\midrule
Admissible examples & $36.53$ & $31.78$ & $14.06$ & $11.92$ & $8.51$\\
Refined upper bounds & $56.09$ & $53.48$ & $22.63$ & $18.04$ & $12.09$\\
Original upper bounds & $90$ & $79$ & $46$ & $42$ & $29$\\
\bottomrule
\end{tabular}
\end{center}
The ratio of the refined upper bound to the lower bound is less than $1.69$ in each column. The difference between the first and last gaps is already qualitative. A perturbation feasible for the first gap changes it by more than $3$ times the maximum allowed error on the last gap, under exactly the same measurement assumptions.

The first example illustrates the distinction between an intensity error and a frequency error. The $2$ upper panels show the nominal synthetic signals, and the lower panels give the change in each signal for the same perturbation of the $20$ levels. The first spacing decreases by $36.53$ MHz. Every ordinate changes by less than $0.020$, even in the groups of overlapping lines. We have enlarged the vertical scale of the differences by a factor of $50$.
\begin{center}
\begin{tikzpicture}[x=.606cm,y=1cm]
\begin{scope}[shift={(0.0,0)}]
\node[font=\small] at (5,2.38) {$452$ nm};
\foreach \x/\lab in {.5/-6,2.5/-4,4.5/-2,6.5/0,8.5/2}{
 \draw[black!14] (\x,0)--(\x,2);
 \draw[black!14] (\x,-2.36)--(\x,-.36);
 \node[font=\scriptsize,below] at (\x,-2.39) {$\lab$};}
\foreach \h in {0,1,2}{
 \draw[black!15] (0,\h)--(10,\h);
 \node[font=\scriptsize,left] at (0,\h) {$\h$};}
\draw[black!45] (0,2)--(0,0)--(10,0);
\draw[sea,thick,line join=round] plot coordinates {(0.00,0.0001) (2.14,0.0006) (2.33,0.0019) (2.39,0.0056) (2.41,0.0101) (2.42,0.0139) (2.44,0.0265) (2.45,0.0363) (2.46,0.0491) (2.47,0.0654) (2.48,0.0854) (2.49,0.1093) (2.50,0.1367) (2.51,0.1671) (2.54,0.2633) (2.55,0.2912) (2.56,0.3140) (2.57,0.3300) (2.58,0.3378) (2.59,0.3370) (2.60,0.3276) (2.61,0.3103) (2.62,0.2864) (2.63,0.2577) (2.66,0.1614) (2.67,0.1315) (2.68,0.1047) (2.69,0.0815) (2.70,0.0622) (2.71,0.0466) (2.72,0.0344) (2.73,0.0251) (2.75,0.0132) (2.77,0.0072) (2.79,0.0043) (2.86,0.0018) (3.26,0.0017) (3.35,0.0032) (3.39,0.0061) (3.42,0.0135) (3.43,0.0184) (3.44,0.0254) (3.45,0.0351) (3.46,0.0483) (3.47,0.0657) (3.48,0.0880) (3.49,0.1159) (3.50,0.1497) (3.51,0.1891) (3.52,0.2334) (3.55,0.3798) (3.56,0.4248) (3.57,0.4632) (3.58,0.4922) (3.59,0.5096) (3.60,0.5142) (3.61,0.5055) (3.62,0.4842) (3.63,0.4519) (3.64,0.4111) (3.65,0.3646) (3.67,0.2659) (3.68,0.2189) (3.69,0.1760) (3.70,0.1384) (3.71,0.1065) (3.72,0.0804) (3.73,0.0597) (3.74,0.0437) (3.75,0.0318) (3.76,0.0230) (3.77,0.0168) (3.79,0.0093) (3.81,0.0058) (3.88,0.0025) (4.28,0.0019) (4.39,0.0032) (4.44,0.0059) (4.47,0.0119) (4.49,0.0217) (4.50,0.0298) (4.51,0.0409) (4.52,0.0560) (4.53,0.0759) (4.54,0.1012) (4.55,0.1325) (4.56,0.1702) (4.57,0.2138) (4.58,0.2625) (4.61,0.4198) (4.62,0.4668) (4.63,0.5060) (4.64,0.5346) (4.65,0.5503) (4.66,0.5520) (4.67,0.5396) (4.68,0.5139) (4.69,0.4770) (4.70,0.4315) (4.71,0.3806) (4.73,0.2747) (4.74,0.2251) (4.75,0.1802) (4.76,0.1412) (4.77,0.1084) (4.78,0.0817) (4.79,0.0607) (4.80,0.0446) (4.81,0.0326) (4.82,0.0239) (4.84,0.0134) (4.86,0.0083) (4.89,0.0054) (4.93,0.0041) (5.06,0.0038) (5.19,0.0058) (5.26,0.0094) (5.30,0.0155) (5.32,0.0233) (5.33,0.0299) (5.34,0.0396) (5.35,0.0535) (5.36,0.0733) (5.37,0.1010) (5.38,0.1390) (5.39,0.1898) (5.40,0.2560) (5.41,0.3397) (5.42,0.4423) (5.43,0.5641) (5.44,0.7035) (5.45,0.8571) (5.47,1.1830) (5.48,1.3389) (5.49,1.4776) (5.50,1.5898) (5.51,1.6679) (5.52,1.7064) (5.53,1.7031) (5.54,1.6594) (5.55,1.5800) (5.56,1.4724) (5.57,1.3461) (5.59,1.0781) (5.60,0.9545) (5.61,0.8469) (5.62,0.7588) (5.63,0.6912) (5.64,0.6425) (5.65,0.6093) (5.66,0.5873) (5.68,0.5567) (5.69,0.5396) (5.70,0.5172) (5.71,0.4881) (5.72,0.4522) (5.73,0.4104) (5.74,0.3645) (5.76,0.2689) (5.77,0.2235) (5.78,0.1820) (5.79,0.1454) (5.80,0.1142) (5.81,0.0886) (5.82,0.0682) (5.83,0.0525) (5.84,0.0408) (5.85,0.0324) (5.86,0.0266) (5.88,0.0213) (5.90,0.0227) (5.91,0.0262) (5.92,0.0321) (5.93,0.0411) (5.94,0.0542) (5.95,0.0724) (5.96,0.0971) (5.97,0.1295) (5.98,0.1708) (5.99,0.2217) (6.00,0.2824) (6.01,0.3523) (6.02,0.4298) (6.04,0.5954) (6.05,0.6753) (6.06,0.7469) (6.07,0.8052) (6.08,0.8460) (6.09,0.8663) (6.10,0.8643) (6.11,0.8403) (6.12,0.7961) (6.13,0.7351) (6.14,0.6617) (6.15,0.5806) (6.17,0.4151) (6.18,0.3386) (6.19,0.2699) (6.20,0.2106) (6.21,0.1611) (6.22,0.1211) (6.23,0.0898) (6.24,0.0660) (6.25,0.0483) (6.26,0.0355) (6.27,0.0264) (6.29,0.0157) (6.31,0.0108) (6.35,0.0073) (6.41,0.0068) (6.45,0.0096) (6.47,0.0139) (6.49,0.0232) (6.50,0.0309) (6.51,0.0416) (6.52,0.0560) (6.53,0.0749) (6.54,0.0991) (6.55,0.1293) (6.56,0.1658) (6.57,0.2086) (6.58,0.2572) (6.59,0.3105) (6.61,0.4231) (6.62,0.4773) (6.63,0.5261) (6.64,0.5665) (6.65,0.5958) (6.66,0.6121) (6.67,0.6141) (6.68,0.6017) (6.69,0.5758) (6.70,0.5381) (6.71,0.4912) (6.72,0.4381) (6.74,0.3250) (6.75,0.2706) (6.76,0.2204) (6.77,0.1757) (6.78,0.1373) (6.79,0.1054) (6.80,0.0795) (6.81,0.0592) (6.82,0.0436) (6.83,0.0320) (6.84,0.0235) (6.85,0.0175) (6.87,0.0102) (6.90,0.0057) (6.95,0.0035) (7.03,0.0030) (7.08,0.0061) (7.10,0.0098) (7.12,0.0160) (7.14,0.0251) (7.20,0.0597) (7.22,0.0656) (7.23,0.0662) (7.24,0.0652) (7.26,0.0584) (7.31,0.0289) (7.34,0.0146) (7.36,0.0086) (7.39,0.0038) (7.43,0.0018) (7.52,0.0013) (7.68,0.0049) (7.79,0.0032) (7.83,0.0060) (7.86,0.0142) (7.88,0.0256) (7.89,0.0338) (7.90,0.0439) (7.92,0.0695) (7.96,0.1321) (7.97,0.1458) (7.98,0.1568) (7.99,0.1643) (8.00,0.1678) (8.01,0.1670) (8.02,0.1620) (8.03,0.1531) (8.04,0.1410) (8.05,0.1266) (8.09,0.0644) (8.11,0.0400) (8.12,0.0306) (8.14,0.0172) (8.15,0.0127) (8.17,0.0070) (8.20,0.0033) (8.26,0.0018) (8.68,0.0031) (8.80,0.0069) (8.83,0.0108) (8.85,0.0168) (8.86,0.0219) (8.87,0.0291) (8.88,0.0391) (8.89,0.0529) (8.90,0.0713) (8.91,0.0954) (8.92,0.1260) (8.93,0.1638) (8.94,0.2090) (8.95,0.2611) (8.96,0.3192) (8.99,0.5076) (9.00,0.5654) (9.01,0.6156) (9.02,0.6556) (9.03,0.6841) (9.04,0.7008) (9.05,0.7072) (9.06,0.7059) (9.08,0.6964) (9.09,0.6974) (9.10,0.7082) (9.11,0.7319) (9.12,0.7705) (9.13,0.8242) (9.14,0.8913) (9.15,0.9688) (9.17,1.1357) (9.18,1.2141) (9.19,1.2812) (9.20,1.3321) (9.21,1.3626) (9.22,1.3697) (9.23,1.3522) (9.24,1.3103) (9.25,1.2458) (9.26,1.1617) (9.27,1.0622) (9.28,0.9522) (9.30,0.7203) (9.31,0.6078) (9.32,0.5027) (9.33,0.4077) (9.34,0.3243) (9.35,0.2533) (9.36,0.1946) (9.37,0.1472) (9.38,0.1100) (9.39,0.0815) (9.40,0.0601) (9.41,0.0445) (9.42,0.0332) (9.43,0.0251) (9.45,0.0155) (9.47,0.0108) (9.49,0.0082) (9.55,0.0049) (9.64,0.0030) (10.00,0.0009)};
\begin{scope}[shift={(0,-1.36)}]
\foreach \h/\v in {-1/-.02,0/0,1/.02}{
 \draw[black!30,densely dashed] (0,\h)--(10,\h);
 \node[font=\scriptsize,left] at (0,\h) {$\v$};}
\draw[black!45] (0,-1)--(0,1);
\draw[black!45] (0,0)--(10,0);
\draw[rust,semithick,line join=round] plot coordinates {(0.00,0.0007) (1.97,0.0043) (2.22,0.0111) (2.28,0.0169) (2.32,0.0259) (2.35,0.0435) (2.37,0.0697) (2.38,0.0910) (2.39,0.1201) (2.40,0.1594) (2.41,0.2107) (2.42,0.2761) (2.43,0.3563) (2.44,0.4508) (2.45,0.5572) (2.47,0.7820) (2.48,0.8822) (2.49,0.9584) (2.50,0.9978) (2.51,0.9888) (2.52,0.9231) (2.53,0.7973) (2.54,0.6146) (2.55,0.3846) (2.56,0.1234) (2.57,-0.1487) (2.58,-0.4099) (2.59,-0.6392) (2.60,-0.8196) (2.61,-0.9405) (2.62,-0.9978) (2.63,-0.9948) (2.64,-0.9402) (2.65,-0.8468) (2.66,-0.7290) (2.68,-0.4736) (2.69,-0.3569) (2.70,-0.2560) (2.71,-0.1736) (2.72,-0.1095) (2.73,-0.0623) (2.74,-0.0292) (2.75,-0.0072) (2.76,0.0065) (2.77,0.0144) (2.79,0.0201) (2.99,0.0110) (3.23,0.0171) (3.32,0.0310) (3.35,0.0451) (3.37,0.0644) (3.39,0.1011) (3.40,0.1301) (3.41,0.1689) (3.42,0.2198) (3.43,0.2844) (3.44,0.3639) (3.45,0.4578) (3.46,0.5636) (3.48,0.7875) (3.49,0.8868) (3.50,0.9613) (3.51,0.9978) (3.52,0.9840) (3.53,0.9113) (3.54,0.7764) (3.55,0.5829) (3.56,0.3417) (3.57,0.0706) (3.58,-0.2084) (3.59,-0.4713) (3.60,-0.6957) (3.61,-0.8640) (3.62,-0.9655) (3.63,-0.9978) (3.64,-0.9661) (3.65,-0.8820) (3.66,-0.7611) (3.68,-0.4750) (3.69,-0.3384) (3.70,-0.2192) (3.71,-0.1222) (3.72,-0.0487) (3.73,0.0030) (3.74,0.0362) (3.75,0.0548) (3.76,0.0630) (3.77,0.0642) (3.85,0.0303) (3.93,0.0191) (4.07,0.0144) (4.24,0.0167) (4.34,0.0234) (4.40,0.0341) (4.43,0.0457) (4.49,0.0839) (4.50,0.0836) (4.51,0.0750) (4.52,0.0541) (4.53,0.0166) (4.54,-0.0420) (4.55,-0.1246) (4.56,-0.2321) (4.57,-0.3621) (4.59,-0.6591) (4.60,-0.8005) (4.61,-0.9153) (4.62,-0.9860) (4.63,-0.9978) (4.64,-0.9410) (4.65,-0.8132) (4.66,-0.6203) (4.67,-0.3765) (4.68,-0.1021) (4.69,0.1790) (4.70,0.4426) (4.71,0.6678) (4.72,0.8395) (4.73,0.9497) (4.74,0.9978) (4.75,0.9899) (4.76,0.9364) (4.77,0.8505) (4.78,0.7455) (4.80,0.5240) (4.81,0.4240) (4.82,0.3372) (4.83,0.2651) (4.84,0.2076) (4.85,0.1630) (4.86,0.1294) (4.87,0.1046) (4.88,0.0866) (4.90,0.0645) (4.94,0.0467) (5.02,0.0399) (5.13,0.0489) (5.21,0.0714) (5.24,0.0883) (5.26,0.1059) (5.28,0.1334) (5.29,0.1533) (5.30,0.1793) (5.31,0.2133) (5.32,0.2572) (5.33,0.3132) (5.34,0.3830) (5.35,0.4671) (5.36,0.5645) (5.38,0.7803) (5.39,0.8809) (5.40,0.9588) (5.41,0.9978) (5.42,0.9813) (5.43,0.8959) (5.44,0.7345) (5.45,0.4996) (5.46,0.2055) (5.48,-0.4454) (5.49,-0.7248) (5.50,-0.9195) (5.51,-0.9978) (5.52,-0.9430) (5.53,-0.7575) (5.54,-0.4639) (5.55,-0.1023) (5.56,0.2758) (5.57,0.6158) (5.58,0.8684) (5.59,0.9978) (5.60,0.9866) (5.61,0.8383) (5.62,0.5759) (5.63,0.2377) (5.64,-0.1288) (5.65,-0.4742) (5.66,-0.7541) (5.67,-0.9349) (5.68,-0.9978) (5.69,-0.9401) (5.70,-0.7743) (5.71,-0.5256) (5.72,-0.2266) (5.73,0.0873) (5.74,0.3834) (5.75,0.6350) (5.76,0.8249) (5.77,0.9453) (5.78,0.9978) (5.79,0.9909) (5.80,0.9376) (5.81,0.8531) (5.84,0.5464) (5.85,0.4584) (5.86,0.3861) (5.87,0.3309) (5.88,0.2929) (5.89,0.2711) (5.90,0.2642) (5.91,0.2703) (5.92,0.2875) (5.95,0.3724) (5.96,0.3946) (5.97,0.4015) (5.98,0.3843) (5.99,0.3347) (6.00,0.2461) (6.01,0.1160) (6.02,-0.0528) (6.03,-0.2511) (6.04,-0.4629) (6.05,-0.6669) (6.06,-0.8391) (6.07,-0.9557) (6.08,-0.9978) (6.09,-0.9542) (6.10,-0.8242) (6.11,-0.6180) (6.12,-0.3552) (6.14,0.2316) (6.15,0.4996) (6.16,0.7197) (6.17,0.8782) (6.18,0.9699) (6.19,0.9978) (6.20,0.9712) (6.21,0.9031) (6.22,0.8081) (6.24,0.5897) (6.25,0.4861) (6.26,0.3942) (6.27,0.3166) (6.28,0.2536) (6.29,0.2041) (6.30,0.1662) (6.31,0.1378) (6.32,0.1169) (6.34,0.0904) (6.37,0.0717) (6.43,0.0541) (6.45,0.0389) (6.46,0.0247) (6.47,0.0033) (6.48,-0.0278) (6.49,-0.0714) (6.50,-0.1302) (6.51,-0.2062) (6.52,-0.3001) (6.53,-0.4107) (6.56,-0.7870) (6.57,-0.8935) (6.58,-0.9684) (6.59,-0.9978) (6.60,-0.9708) (6.61,-0.8813) (6.62,-0.7293) (6.63,-0.5224) (6.64,-0.2746) (6.66,0.2633) (6.67,0.5098) (6.68,0.7159) (6.69,0.8687) (6.70,0.9624) (6.71,0.9978) (6.72,0.9816) (6.73,0.9246) (6.74,0.8392) (6.77,0.5302) (6.78,0.4375) (6.79,0.3571) (6.80,0.2900) (6.81,0.2356) (6.82,0.1924) (6.83,0.1585) (6.84,0.1321) (6.85,0.1115) (6.87,0.0827) (6.89,0.0644) (6.92,0.0477) (6.99,0.0309) (7.08,0.0285) (7.10,0.0200) (7.11,0.0106) (7.13,-0.0236) (7.14,-0.0501) (7.15,-0.0829) (7.16,-0.1214) (7.19,-0.2513) (7.20,-0.2895) (7.21,-0.3195) (7.22,-0.3387) (7.23,-0.3452) (7.24,-0.3385) (7.25,-0.3192) (7.26,-0.2893) (7.27,-0.2516) (7.30,-0.1247) (7.32,-0.0559) (7.33,-0.0307) (7.34,-0.0117) (7.35,0.0016) (7.37,0.0152) (7.40,0.0177) (7.50,0.0074) (7.53,0.0000) (7.55,-0.0102) (7.58,-0.0388) (7.60,-0.0678) (7.64,-0.1363) (7.66,-0.1616) (7.67,-0.1686) (7.68,-0.1709) (7.70,-0.1609) (7.71,-0.1491) (7.73,-0.1155) (7.77,-0.0293) (7.79,0.0206) (7.80,0.0502) (7.81,0.0854) (7.82,0.1285) (7.83,0.1820) (7.84,0.2479) (7.85,0.3276) (7.86,0.4212) (7.87,0.5266) (7.89,0.7529) (7.90,0.8572) (7.91,0.9409) (7.92,0.9916) (7.93,0.9978) (7.94,0.9507) (7.95,0.8456) (7.96,0.6840) (7.97,0.4731) (7.98,0.2266) (8.00,-0.2991) (8.01,-0.5378) (8.02,-0.7363) (8.03,-0.8822) (8.04,-0.9693) (8.05,-0.9978) (8.06,-0.9735) (8.07,-0.9066) (8.08,-0.8093) (8.11,-0.4583) (8.12,-0.3529) (8.13,-0.2621) (8.14,-0.1875) (8.15,-0.1289) (8.16,-0.0845) (8.17,-0.0521) (8.18,-0.0293) (8.20,-0.0036) (8.22,0.0071) (8.24,0.0110) (8.54,0.0195) (8.70,0.0370) (8.76,0.0562) (8.78,0.0695) (8.80,0.0925) (8.81,0.1104) (8.82,0.1347) (8.83,0.1674) (8.84,0.2108) (8.85,0.2672) (8.86,0.3383) (8.87,0.4249) (8.88,0.5258) (8.90,0.7523) (8.91,0.8604) (8.92,0.9475) (8.93,0.9978) (8.94,0.9952) (8.95,0.9261) (8.96,0.7829) (8.97,0.5662) (8.98,0.2876) (8.99,-0.0303) (9.00,-0.3555) (9.01,-0.6499) (9.02,-0.8750) (9.03,-0.9978) (9.04,-0.9971) (9.05,-0.8680) (9.06,-0.6238) (9.07,-0.2954) (9.08,0.0732) (9.09,0.4310) (9.10,0.7286) (9.11,0.9257) (9.12,0.9978) (9.13,0.9401) (9.14,0.7675) (9.15,0.5113) (9.17,-0.0842) (9.18,-0.3429) (9.19,-0.5384) (9.20,-0.6615) (9.21,-0.7187) (9.22,-0.7283) (9.24,-0.7021) (9.25,-0.7077) (9.26,-0.7398) (9.27,-0.7960) (9.29,-0.9324) (9.30,-0.9807) (9.31,-0.9978) (9.32,-0.9766) (9.33,-0.9167) (9.34,-0.8239) (9.35,-0.7077) (9.37,-0.4510) (9.38,-0.3307) (9.39,-0.2253) (9.40,-0.1380) (9.41,-0.0696) (9.42,-0.0189) (9.43,0.0166) (9.44,0.0398) (9.45,0.0537) (9.46,0.0610) (9.48,0.0636) (9.58,0.0372) (9.67,0.0243) (9.81,0.0147) (10.00,0.0089)};
\end{scope}
\node[font=\small] at (5,-3.08) {Frequency in GHz};
\end{scope}
\begin{scope}[shift={(12.15,0)}]
\node[font=\small] at (5,2.38) {$468$ nm};
\foreach \x/\lab in {.5/-6,2.5/-4,4.5/-2,6.5/0,8.5/2}{
 \draw[black!14] (\x,0)--(\x,2);
 \draw[black!14] (\x,-2.36)--(\x,-.36);
 \node[font=\scriptsize,below] at (\x,-2.39) {$\lab$};}
\foreach \h in {0,1,2}{
 \draw[black!15] (0,\h)--(10,\h);
 \node[font=\scriptsize,left] at (0,\h) {$\h$};}
\draw[black!45] (0,2)--(0,0)--(10,0);
\draw[sea,thick,line join=round] plot coordinates {(0.00,0.0002) (0.65,0.0013) (0.72,0.0049) (0.82,0.0169) (0.86,0.0191) (0.90,0.0173) (1.01,0.0045) (1.09,0.0010) (1.92,0.0015) (1.98,0.0043) (2.02,0.0096) (2.06,0.0193) (2.14,0.0446) (2.16,0.0481) (2.18,0.0490) (2.20,0.0472) (2.22,0.0430) (2.29,0.0204) (2.33,0.0103) (2.37,0.0047) (2.41,0.0023) (2.56,0.0009) (3.01,0.0017) (3.15,0.0032) (3.22,0.0065) (3.25,0.0110) (3.28,0.0204) (3.30,0.0315) (3.31,0.0390) (3.33,0.0590) (3.35,0.0865) (3.37,0.1219) (3.39,0.1640) (3.43,0.2547) (3.44,0.2749) (3.45,0.2927) (3.46,0.3073) (3.47,0.3182) (3.48,0.3249) (3.49,0.3271) (3.50,0.3247) (3.51,0.3179) (3.52,0.3068) (3.53,0.2921) (3.54,0.2742) (3.55,0.2539) (3.60,0.1416) (3.62,0.1028) (3.63,0.0862) (3.64,0.0715) (3.66,0.0481) (3.67,0.0391) (3.69,0.0256) (3.71,0.0169) (3.73,0.0116) (3.76,0.0073) (3.79,0.0053) (3.97,0.0039) (4.09,0.0073) (4.13,0.0131) (4.16,0.0234) (4.18,0.0356) (4.19,0.0440) (4.20,0.0542) (4.21,0.0664) (4.22,0.0809) (4.23,0.0977) (4.24,0.1168) (4.25,0.1383) (4.27,0.1873) (4.31,0.2951) (4.32,0.3198) (4.33,0.3418) (4.34,0.3604) (4.35,0.3746) (4.36,0.3840) (4.37,0.3881) (4.38,0.3869) (4.39,0.3802) (4.40,0.3684) (4.41,0.3521) (4.42,0.3319) (4.43,0.3086) (4.48,0.1764) (4.49,0.1523) (4.50,0.1303) (4.51,0.1106) (4.52,0.0935) (4.53,0.0790) (4.54,0.0671) (4.55,0.0577) (4.56,0.0506) (4.57,0.0457) (4.58,0.0429) (4.59,0.0419) (4.61,0.0447) (4.62,0.0482) (4.64,0.0583) (4.69,0.0923) (4.71,0.1038) (4.73,0.1110) (4.75,0.1127) (4.77,0.1084) (4.79,0.0989) (4.81,0.0857) (4.86,0.0487) (4.88,0.0365) (4.90,0.0269) (4.92,0.0200) (4.94,0.0156) (4.96,0.0132) (4.99,0.0130) (5.02,0.0173) (5.04,0.0238) (5.05,0.0286) (5.07,0.0425) (5.08,0.0521) (5.09,0.0638) (5.10,0.0778) (5.11,0.0944) (5.12,0.1136) (5.13,0.1355) (5.14,0.1600) (5.16,0.2158) (5.20,0.3378) (5.21,0.3655) (5.22,0.3901) (5.23,0.4106) (5.24,0.4263) (5.25,0.4363) (5.26,0.4404) (5.27,0.4383) (5.28,0.4302) (5.29,0.4163) (5.30,0.3973) (5.31,0.3739) (5.32,0.3471) (5.33,0.3179) (5.36,0.2257) (5.38,0.1688) (5.39,0.1435) (5.40,0.1208) (5.41,0.1007) (5.42,0.0834) (5.43,0.0686) (5.44,0.0562) (5.45,0.0459) (5.47,0.0310) (5.49,0.0216) (5.51,0.0160) (5.53,0.0128) (5.59,0.0104) (5.64,0.0143) (5.66,0.0182) (5.68,0.0243) (5.71,0.0385) (5.73,0.0519) (5.75,0.0680) (5.80,0.1131) (5.83,0.1354) (5.85,0.1461) (5.89,0.1617) (5.91,0.1726) (5.92,0.1803) (5.93,0.1902) (5.94,0.2026) (5.95,0.2176) (5.96,0.2351) (5.98,0.2770) (6.02,0.3705) (6.03,0.3907) (6.04,0.4076) (6.05,0.4204) (6.06,0.4284) (6.07,0.4311) (6.08,0.4283) (6.09,0.4200) (6.10,0.4065) (6.11,0.3883) (6.12,0.3662) (6.13,0.3409) (6.17,0.2273) (6.19,0.1749) (6.20,0.1519) (6.21,0.1316) (6.22,0.1141) (6.23,0.0996) (6.24,0.0880) (6.25,0.0794) (6.26,0.0738) (6.27,0.0711) (6.28,0.0715) (6.29,0.0753) (6.30,0.0827) (6.31,0.0941) (6.32,0.1103) (6.33,0.1320) (6.34,0.1599) (6.35,0.1951) (6.36,0.2385) (6.37,0.2910) (6.38,0.3533) (6.39,0.4260) (6.40,0.5093) (6.41,0.6029) (6.42,0.7060) (6.43,0.8173) (6.44,0.9348) (6.46,1.1772) (6.47,1.2953) (6.48,1.4065) (6.49,1.5067) (6.50,1.5924) (6.51,1.6603) (6.52,1.7079) (6.53,1.7336) (6.54,1.7367) (6.55,1.7176) (6.56,1.6777) (6.57,1.6195) (6.58,1.5461) (6.59,1.4611) (6.60,1.3686) (6.62,1.1769) (6.63,1.0847) (6.64,0.9988) (6.65,0.9212) (6.66,0.8529) (6.67,0.7945) (6.68,0.7457) (6.69,0.7055) (6.70,0.6729) (6.71,0.6462) (6.72,0.6239) (6.74,0.5870) (6.78,0.5208) (6.79,0.5058) (6.80,0.4930) (6.81,0.4837) (6.82,0.4793) (6.83,0.4811) (6.84,0.4907) (6.85,0.5090) (6.86,0.5368) (6.87,0.5746) (6.88,0.6220) (6.89,0.6785) (6.90,0.7426) (6.91,0.8127) (6.93,0.9607) (6.94,1.0328) (6.95,1.0997) (6.96,1.1584) (6.97,1.2060) (6.98,1.2403) (6.99,1.2597) (7.00,1.2632) (7.01,1.2506) (7.02,1.2226) (7.03,1.1806) (7.04,1.1265) (7.05,1.0628) (7.06,0.9922) (7.09,0.7677) (7.10,0.6969) (7.11,0.6315) (7.12,0.5724) (7.13,0.5205) (7.14,0.4758) (7.15,0.4381) (7.16,0.4069) (7.17,0.3812) (7.18,0.3601) (7.19,0.3427) (7.20,0.3282) (7.21,0.3157) (7.23,0.2955) (7.25,0.2812) (7.26,0.2770) (7.27,0.2757) (7.28,0.2779) (7.29,0.2845) (7.30,0.2962) (7.31,0.3137) (7.32,0.3373) (7.33,0.3673) (7.34,0.4035) (7.35,0.4454) (7.36,0.4922) (7.37,0.5427) (7.39,0.6478) (7.40,0.6987) (7.41,0.7457) (7.42,0.7868) (7.43,0.8200) (7.44,0.8437) (7.45,0.8568) (7.46,0.8586) (7.47,0.8488) (7.48,0.8278) (7.49,0.7964) (7.50,0.7558) (7.51,0.7078) (7.52,0.6541) (7.53,0.5967) (7.55,0.4786) (7.56,0.4214) (7.57,0.3675) (7.58,0.3180) (7.59,0.2737) (7.60,0.2353) (7.61,0.2030) (7.62,0.1771) (7.63,0.1576) (7.64,0.1443) (7.65,0.1372) (7.66,0.1360) (7.67,0.1406) (7.68,0.1506) (7.69,0.1660) (7.70,0.1863) (7.71,0.2111) (7.72,0.2399) (7.73,0.2721) (7.74,0.3070) (7.77,0.4167) (7.78,0.4512) (7.79,0.4825) (7.80,0.5094) (7.81,0.5311) (7.82,0.5466) (7.83,0.5555) (7.84,0.5576) (7.85,0.5532) (7.86,0.5427) (7.87,0.5270) (7.88,0.5073) (7.92,0.4156) (7.93,0.3964) (7.94,0.3809) (7.95,0.3698) (7.96,0.3634) (7.97,0.3619) (7.98,0.3647) (7.99,0.3714) (8.00,0.3809) (8.03,0.4159) (8.04,0.4256) (8.05,0.4325) (8.06,0.4358) (8.07,0.4347) (8.08,0.4289) (8.09,0.4183) (8.10,0.4031) (8.11,0.3837) (8.12,0.3607) (8.13,0.3348) (8.17,0.2193) (8.19,0.1653) (8.20,0.1412) (8.21,0.1194) (8.22,0.1001) (8.23,0.0832) (8.24,0.0688) (8.25,0.0566) (8.26,0.0464) (8.27,0.0381) (8.29,0.0258) (8.32,0.0154) (8.35,0.0103) (8.40,0.0067) (8.59,0.0033) (10.00,0.0006)};
\begin{scope}[shift={(0,-1.36)}]
\foreach \h/\v in {-1/-.02,0/0,1/.02}{
 \draw[black!30,densely dashed] (0,\h)--(10,\h);
 \node[font=\scriptsize,left] at (0,\h) {$\v$};}
\draw[black!45] (0,-1)--(0,1);
\draw[black!45] (0,0)--(10,0);
\draw[rust,semithick,line join=round] plot coordinates {(0.00,0.0017) (0.47,0.0033) (0.63,0.0081) (0.71,0.0212) (0.83,0.0706) (0.87,0.0768) (0.91,0.0689) (1.02,0.0227) (1.11,0.0081) (1.32,0.0042) (1.92,0.0058) (1.97,-0.0064) (2.05,-0.0575) (2.07,-0.0629) (2.09,-0.0550) (2.10,-0.0444) (2.12,-0.0081) (2.14,0.0476) (2.18,0.1903) (2.20,0.2551) (2.22,0.3005) (2.23,0.3137) (2.24,0.3200) (2.25,0.3196) (2.26,0.3129) (2.28,0.2836) (2.34,0.1458) (2.36,0.1063) (2.38,0.0755) (2.41,0.0449) (2.45,0.0247) (2.49,0.0167) (2.56,0.0122) (2.84,0.0129) (3.03,0.0219) (3.14,0.0402) (3.18,0.0587) (3.21,0.0866) (3.23,0.1181) (3.24,0.1396) (3.26,0.1980) (3.27,0.2363) (3.28,0.2816) (3.29,0.3342) (3.30,0.3941) (3.32,0.5340) (3.35,0.7687) (3.36,0.8420) (3.37,0.9060) (3.38,0.9564) (3.39,0.9884) (3.40,0.9978) (3.41,0.9812) (3.42,0.9363) (3.43,0.8622) (3.44,0.7595) (3.45,0.6310) (3.46,0.4807) (3.47,0.3146) (3.49,-0.0373) (3.50,-0.2079) (3.51,-0.3651) (3.52,-0.5027) (3.53,-0.6157) (3.54,-0.7011) (3.55,-0.7572) (3.56,-0.7845) (3.57,-0.7849) (3.58,-0.7616) (3.59,-0.7186) (3.60,-0.6607) (3.61,-0.5926) (3.64,-0.3698) (3.65,-0.3006) (3.66,-0.2377) (3.67,-0.1822) (3.68,-0.1345) (3.69,-0.0946) (3.70,-0.0621) (3.72,-0.0159) (3.73,-0.0006) (3.75,0.0188) (3.79,0.0320) (4.05,0.0352) (4.09,0.0298) (4.12,0.0092) (4.14,-0.0223) (4.15,-0.0462) (4.16,-0.0770) (4.17,-0.1157) (4.18,-0.1634) (4.19,-0.2204) (4.20,-0.2871) (4.21,-0.3631) (4.22,-0.4471) (4.25,-0.7229) (4.26,-0.8100) (4.27,-0.8866) (4.28,-0.9469) (4.29,-0.9857) (4.30,-0.9978) (4.31,-0.9794) (4.32,-0.9280) (4.33,-0.8429) (4.34,-0.7252) (4.35,-0.5783) (4.36,-0.4074) (4.37,-0.2194) (4.39,0.1755) (4.40,0.3652) (4.41,0.5392) (4.42,0.6906) (4.43,0.8144) (4.44,0.9074) (4.45,0.9684) (4.46,0.9978) (4.47,0.9978) (4.48,0.9718) (4.49,0.9238) (4.50,0.8586) (4.51,0.7806) (4.52,0.6941) (4.56,0.3237) (4.58,0.1463) (4.61,-0.1039) (4.64,-0.3349) (4.66,-0.4697) (4.67,-0.5272) (4.68,-0.5760) (4.69,-0.6143) (4.70,-0.6407) (4.71,-0.6542) (4.72,-0.6543) (4.73,-0.6411) (4.74,-0.6152) (4.75,-0.5778) (4.76,-0.5307) (4.77,-0.4761) (4.81,-0.2306) (4.83,-0.1218) (4.84,-0.0760) (4.85,-0.0367) (4.86,-0.0042) (4.88,0.0423) (4.90,0.0682) (4.92,0.0804) (4.99,0.0909) (5.06,0.1126) (5.08,0.1112) (5.09,0.1058) (5.11,0.0807) (5.12,0.0585) (5.13,0.0286) (5.14,-0.0101) (5.15,-0.0582) (5.16,-0.1160) (5.17,-0.1833) (5.18,-0.2595) (5.20,-0.4325) (5.23,-0.7067) (5.24,-0.7894) (5.25,-0.8619) (5.26,-0.9212) (5.27,-0.9648) (5.28,-0.9906) (5.29,-0.9978) (5.30,-0.9861) (5.31,-0.9564) (5.32,-0.9103) (5.33,-0.8502) (5.34,-0.7789) (5.35,-0.6996) (5.38,-0.4461) (5.40,-0.2914) (5.41,-0.2240) (5.42,-0.1646) (5.43,-0.1134) (5.44,-0.0704) (5.45,-0.0352) (5.46,-0.0070) (5.47,0.0150) (5.49,0.0438) (5.52,0.0613) (5.56,0.0596) (5.58,0.0515) (5.60,0.0368) (5.62,0.0117) (5.63,-0.0065) (5.65,-0.0579) (5.66,-0.0928) (5.67,-0.1349) (5.68,-0.1844) (5.69,-0.2417) (5.70,-0.3063) (5.71,-0.3775) (5.75,-0.6896) (5.76,-0.7596) (5.77,-0.8188) (5.78,-0.8633) (5.79,-0.8892) (5.80,-0.8934) (5.81,-0.8734) (5.82,-0.8277) (5.83,-0.7560) (5.84,-0.6595) (5.85,-0.5401) (5.86,-0.4012) (5.87,-0.2470) (5.88,-0.0824) (5.90,0.2566) (5.91,0.4198) (5.92,0.5715) (5.93,0.7068) (5.94,0.8209) (5.95,0.9096) (5.96,0.9695) (5.97,0.9978) (5.98,0.9924) (5.99,0.9526) (6.00,0.8784) (6.01,0.7716) (6.02,0.6351) (6.03,0.4735) (6.04,0.2926) (6.07,-0.2921) (6.08,-0.4740) (6.09,-0.6367) (6.10,-0.7737) (6.11,-0.8804) (6.12,-0.9536) (6.13,-0.9925) (6.14,-0.9978) (6.15,-0.9721) (6.16,-0.9193) (6.17,-0.8444) (6.18,-0.7528) (6.19,-0.6500) (6.22,-0.3254) (6.23,-0.2252) (6.24,-0.1336) (6.25,-0.0523) (6.26,0.0177) (6.27,0.0757) (6.28,0.1213) (6.29,0.1544) (6.30,0.1745) (6.31,0.1812) (6.32,0.1737) (6.33,0.1515) (6.34,0.1137) (6.35,0.0597) (6.36,-0.0107) (6.37,-0.0969) (6.38,-0.1977) (6.39,-0.3106) (6.42,-0.6794) (6.43,-0.7922) (6.44,-0.8877) (6.45,-0.9584) (6.46,-0.9970) (6.47,-0.9978) (6.48,-0.9566) (6.49,-0.8719) (6.50,-0.7446) (6.51,-0.5788) (6.52,-0.3813) (6.53,-0.1616) (6.55,0.2980) (6.56,0.5123) (6.57,0.6994) (6.58,0.8482) (6.59,0.9497) (6.60,0.9978) (6.61,0.9894) (6.62,0.9249) (6.63,0.8080) (6.64,0.6454) (6.65,0.4467) (6.66,0.2232) (6.68,-0.2459) (6.69,-0.4652) (6.70,-0.6580) (6.71,-0.8141) (6.72,-0.9256) (6.73,-0.9876) (6.74,-0.9978) (6.75,-0.9571) (6.76,-0.8690) (6.77,-0.7394) (6.78,-0.5758) (6.79,-0.3871) (6.82,0.2344) (6.83,0.4298) (6.84,0.6057) (6.85,0.7556) (6.86,0.8738) (6.87,0.9557) (6.88,0.9978) (6.89,0.9978) (6.90,0.9546) (6.91,0.8686) (6.92,0.7420) (6.93,0.5787) (6.94,0.3849) (6.95,0.1689) (6.97,-0.2878) (6.98,-0.5039) (6.99,-0.6944) (7.00,-0.8471) (7.01,-0.9510) (7.02,-0.9978) (7.03,-0.9826) (7.04,-0.9046) (7.05,-0.7671) (7.06,-0.5779) (7.07,-0.3488) (7.08,-0.0946) (7.09,0.1673) (7.10,0.4187) (7.11,0.6419) (7.12,0.8208) (7.13,0.9424) (7.14,0.9978) (7.15,0.9829) (7.16,0.8987) (7.17,0.7514) (7.18,0.5517) (7.19,0.3141) (7.21,-0.2059) (7.22,-0.4520) (7.23,-0.6663) (7.24,-0.8349) (7.25,-0.9475) (7.26,-0.9978) (7.27,-0.9838) (7.28,-0.9077) (7.29,-0.7755) (7.30,-0.5965) (7.31,-0.3825) (7.34,0.3323) (7.35,0.5481) (7.36,0.7312) (7.37,0.8718) (7.38,0.9622) (7.39,0.9978) (7.40,0.9771) (7.41,0.9017) (7.42,0.7765) (7.43,0.6091) (7.44,0.4095) (7.45,0.1892) (7.47,-0.2633) (7.48,-0.4713) (7.49,-0.6531) (7.50,-0.8008) (7.51,-0.9088) (7.52,-0.9744) (7.53,-0.9978) (7.54,-0.9811) (7.55,-0.9287) (7.56,-0.8462) (7.57,-0.7397) (7.58,-0.6159) (7.59,-0.4808) (7.62,-0.0563) (7.64,0.2119) (7.65,0.3370) (7.66,0.4552) (7.67,0.5660) (7.68,0.6686) (7.69,0.7616) (7.70,0.8431) (7.71,0.9106) (7.72,0.9611) (7.73,0.9913) (7.74,0.9978) (7.75,0.9778) (7.76,0.9291) (7.77,0.8508) (7.78,0.7433) (7.79,0.6087) (7.80,0.4507) (7.81,0.2746) (7.84,-0.2929) (7.85,-0.4697) (7.86,-0.6283) (7.87,-0.7630) (7.88,-0.8692) (7.89,-0.9443) (7.90,-0.9870) (7.91,-0.9978) (7.92,-0.9781) (7.93,-0.9304) (7.94,-0.8577) (7.95,-0.7632) (7.96,-0.6504) (7.97,-0.5225) (7.98,-0.3827) (7.99,-0.2342) (8.02,0.2312) (8.03,0.3812) (8.04,0.5223) (8.05,0.6507) (8.06,0.7628) (8.07,0.8554) (8.08,0.9261) (8.09,0.9734) (8.10,0.9971) (8.11,0.9978) (8.12,0.9774) (8.13,0.9387) (8.14,0.8851) (8.15,0.8205) (8.18,0.5989) (8.20,0.4597) (8.21,0.3989) (8.22,0.3452) (8.23,0.2989) (8.24,0.2597) (8.26,0.2000) (8.27,0.1780) (8.29,0.1453) (8.32,0.1143) (8.36,0.0889) (8.42,0.0649) (8.50,0.0465) (8.60,0.0340) (8.74,0.0244) (9.19,0.0121) (10.00,0.0056)};
\end{scope}
\node[font=\small] at (5,-3.08) {Frequency in GHz};
\end{scope}
\end{tikzpicture}
\end{center}
The vertical scale labels show the actual values in both rows. The curves in \texttt{traces.py} use the first row of the witness file. For display only we omit points whose linear interpolation errors are below $0.001$ in the signal and $0.00006$ in the difference, before rounding the displayed coordinates. The bound uses all $2002$ samples.

Secondary laser overlap, saturation and sample depletion can distort the angular weights, as discussed by Studer \cite{Thesis}. The tolerance of $10\%$ is a test assumption.

Consider a mean count rate $g f(t)+b(t)$, with positive gain in $[g_-,g_+]$ and background in $[b_-,b_+]$. For any interval $[L,U]$ on that rate with $U\geq b_-$, a valid input for the signal is
\[
 \left[\frac{\max(0,L-b_+)}{g_+},\frac{U-b_-}{g_-}\right].
\]
If $U<b_-$ the bounds are inconsistent. Enlarge the distance intervals for frequency uncertainties or finite bins. Copying upper vertices for each scan allows separate offsets while keeping the $6$ lower levels. Coverage of the input intervals is a separate statistical problem.

For $^{144}{\rm Pm}$ one could use the relative heights to test the $2$ assignments in Theorem \ref{regions} against the original labeling. This requires counts, dwell times, both frequency records and background and gain information. The $^{147}{\rm Pm}$ scans could first test the width and weight ranges. Even with prescribed intervals we have a further problem.

\begin{question}
For the $2$ nominal sampled profiles, with the same width and weight ranges and ordinate tolerance $0.020$, how large can the error of each ground spacing be if one removes the initial windows on the individual centers and assumes increasing ground and upper energies?
\end{question}

One could start with the strongest lines and use differences along both graphs to constrain the other centers. This would link local intensity bounds to global assignments.

\end{document}